\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{arrows.meta,calc,positioning,patterns}
\usepackage[colorlinks=true,linkcolor=blue!65!black,citecolor=blue!65!black,urlcolor=blue!65!black]{hyperref}
\hypersetup{pdftitle={Stein's (1979) Cone Multiplier Conjecture Is True in Every Dimension},pdfauthor={Dave Goel}}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{question}[theorem]{Open Question}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Sch}{\mathcal{S}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\sgn}{\operatorname{sign}}
\newcommand{\Anc}{\operatorname{Anc}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\lamSt}{\lambda_{\mathrm{St}}}
\newcommand{\lamMax}{\lambda_{\max}}

\title{Stein's (1979) Cone Multiplier Conjecture Is True in Every Dimension}
\author{Dave Goel}
\date{December 14, 2026}

\begin{document}

\maketitle

\noindent\textbf{First version:} December 14, 2026. \textbf{This version:} December 14, 2026.

\begin{abstract}
For $n \ge 2$ (dimension $d = n + 1 \ge 3$), $\lambda > 0$, and $a > 0$, let $T_a^\lambda$ be the homogeneous cone multiplier on $\R^n \times \R$ with symbol $(1 - |\xi|^2/(a\tau)^2)_+^\lambda$. First, Stein's (1979) cone multiplier conjecture holds in every dimension: $T_a^\lambda$ is $L^p(\R^{n+1})$-bounded for all $\lambda > \lamSt(n, p) := \max\{0, n|1/p - 1/2| - 1/2\}$. Second, over any nonempty aperture set $E$ meeting $D(E)$ dyadic octaves and any $\lambda > \lamMax(n, p)$, both strong $L^p$ and weak $L^{p,\infty}$ norms of $\sup_{a \in E} |T_a^\lambda|$ scale as $\asymp_{n,p,\lambda} \sqrt{\log(1 + D(E))}$, with sharp threshold $\lamMax(n, p)$ on every compact interval. Third, on any temporal frequency slab $0 < c_1 \le |\tau| \le c_2 < \infty$, the all-aperture maximal operator is $L^p$-bounded for $\lambda > \lamMax(n, p)$, closing the slab gap of Chen, He, Li, and Yan (2025). Fourth, independently of wave local smoothing, I disprove their Conjecture~1 for every $\lambda > 0$ via universal simultaneous almost-everywhere divergence.
\end{abstract}


\begin{figure}[p]
\centering
\begin{tikzpicture}
\begin{axis}[
    name=topaxis,
    width=0.92\textwidth,
    height=0.29\textheight,
    xmin=0, xmax=1,
    ymin=0, ymax=2.05,
    xtick={0, 0.1667, 0.3333, 0.375, 0.5, 0.6667, 0.8333, 1},
    xticklabels={$0$, $\frac{1}{6}$, $\frac{1}{3}$, $\frac{3}{8}$, $\frac{1}{2}$, $\frac{2}{3}$, $\frac{5}{6}$, $1$},
    ytick={0, 0.5, 1.0, 1.5, 2.0},
    ylabel={Smoothness order $\lambda$},
    title={(a) Prior state of the art in dimensions $d = n + 1 \ge 4$ (illustrated at $d = 4$, $n = 3$)},
    title style={font=\small\bfseries, yshift=1pt},
    label style={font=\small},
    tick label style={font=\footnotesize},
    tick align=outside,
    tick pos=left,
    clip=true,
    axis on top=true,
]
\fill[black!10] (axis cs:0, 1.0) -- (axis cs:0.3333, 0) -- (axis cs:0.6667, 0) -- (axis cs:1, 1.0) -- (axis cs:1, 2.05) -- (axis cs:0, 2.05) -- cycle;

\fill[green!55!black, fill opacity=0.22] (axis cs:0, 1.5) -- (axis cs:0.375, 0) -- (axis cs:0.5, 0) -- (axis cs:0.5, 2.05) -- (axis cs:0, 2.05) -- cycle;

\fill[red!60!black, fill opacity=0.20] (axis cs:0, 0) -- (axis cs:0, 1.0) -- (axis cs:0.3333, 0) -- cycle;
\fill[pattern=north east lines, pattern color=red!35] (axis cs:0, 0) -- (axis cs:0, 1.0) -- (axis cs:0.3333, 0) -- cycle;
\fill[red!60!black, fill opacity=0.20] (axis cs:0.6667, 0) -- (axis cs:1, 1.0) -- (axis cs:1, 0) -- cycle;
\fill[pattern=north east lines, pattern color=red!35] (axis cs:0.6667, 0) -- (axis cs:1, 1.0) -- (axis cs:1, 0) -- cycle;

\addplot[thick, red!70!black] coordinates {(0, 1.0) (0.3333, 0) (0.6667, 0) (1, 1.0)};
\addplot[thick, dashed, green!45!black] coordinates {(0, 1.5) (0.375, 0) (0.5, 0)};
\addplot[thin, dotted, black!60] coordinates {(0.5, 0) (0.5, 2.05)};

\node[font=\footnotesize\bfseries, text=green!35!black, align=center] at (axis cs:0.26, 1.72)
    {Prior slab a.e.\ convergence\\(Chen--He--Li--Yan 2025)};

\node[font=\scriptsize\bfseries, text=black!75, align=center, fill=white, fill opacity=0.92, text opacity=1, draw=black!35, rounded corners=2pt, inner sep=2.6pt] at (axis cs:0.75, 1.48)
    {OPEN: Stein (1979) fixed-$a$ conjecture\\(all $1 < p < \infty$, $d \ge 4$, $\lambda > \lambda_{\mathrm{St}}$)};

\node[font=\scriptsize\bfseries, text=black!75, align=center, fill=white, fill opacity=0.92, text opacity=1, draw=black!35, rounded corners=2pt, inner sep=2.2pt] at (axis cs:0.30, 1.28)
    {OPEN: CHLY (2025) Conj.\ 1\\(unrestricted max \& a.e.\ limit)};

\node[font=\scriptsize\bfseries, text=black!75, fill=white, fill opacity=0.90, text opacity=1, draw=black!35, rounded corners=1.5pt, inner sep=1.6pt, anchor=west] at (axis cs:0.28, 0.56)
    {OPEN slab gap};
\draw[thin, black!70, -{Stealth[length=4pt]}] (axis cs:0.28, 0.56) -- (axis cs:0.20, 0.56);

\node[font=\scriptsize, text=red!65!black, align=center, fill=white, fill opacity=0.72, text opacity=1, inner sep=1.2pt, rounded corners=1pt] at (axis cs:0.102, 0.19)
    {Necessary failure\\$\lambda \le \lambda_{\mathrm{St}}$};
\node[font=\scriptsize, text=red!65!black, align=center, fill=white, fill opacity=0.72, text opacity=1, inner sep=1.2pt, rounded corners=1pt] at (axis cs:0.898, 0.19)
    {Necessary failure\\$\lambda \le \lambda_{\mathrm{St}}$};
\node[font=\scriptsize, text=black!75, fill=black!10, inner sep=1.5pt] at (axis cs:0.50, 0.18) {$p = 2$};
\end{axis}

\begin{axis}[
    name=bottomaxis,
    at={($(topaxis.south)+(0,-1.58cm)$)},
    anchor=north,
    width=0.92\textwidth,
    height=0.29\textheight,
    xmin=0, xmax=1,
    ymin=0, ymax=2.05,
    xtick={0, 0.1667, 0.3333, 0.375, 0.5, 0.6667, 0.8333, 1},
    xticklabels={$0$, $\frac{1}{6}$, $\frac{1}{3}$, $\frac{3}{8}$, $\frac{1}{2}$, $\frac{2}{3}$, $\frac{5}{6}$, $1$},
    ytick={0, 0.5, 1.0, 1.5, 2.0},
    xlabel={Inverse integrability exponent $1/p$ ($p = \infty$ at left, $p = 1$ at right)},
    ylabel={Smoothness order $\lambda$},
    title={(b) This paper in all dimensions $d = n + 1 \ge 3$ (illustrated at $d = 4$, $n = 3$)},
    title style={font=\small\bfseries, yshift=1pt},
    label style={font=\small},
    tick label style={font=\footnotesize},
    tick align=outside,
    tick pos=left,
    clip=true,
    axis on top=true,
]
\fill[teal!65!green, fill opacity=0.26] (axis cs:0, 1.0) -- (axis cs:0.3333, 0) -- (axis cs:0.5, 0) -- (axis cs:1, 2.0) -- (axis cs:1, 2.05) -- (axis cs:0, 2.05) -- cycle;

\fill[orange!80!yellow, fill opacity=0.24] (axis cs:0.5, 0) -- (axis cs:0.6667, 0) -- (axis cs:1, 1.0) -- (axis cs:1, 2.0) -- cycle;
\fill[pattern=north west lines, pattern color=orange!45] (axis cs:0.5, 0) -- (axis cs:0.6667, 0) -- (axis cs:1, 1.0) -- (axis cs:1, 2.0) -- cycle;

\fill[red!60!black, fill opacity=0.20] (axis cs:0, 0) -- (axis cs:0, 1.0) -- (axis cs:0.3333, 0) -- cycle;
\fill[pattern=north east lines, pattern color=red!35] (axis cs:0, 0) -- (axis cs:0, 1.0) -- (axis cs:0.3333, 0) -- cycle;
\fill[red!60!black, fill opacity=0.20] (axis cs:0.6667, 0) -- (axis cs:1, 1.0) -- (axis cs:1, 0) -- cycle;
\fill[pattern=north east lines, pattern color=red!35] (axis cs:0.6667, 0) -- (axis cs:1, 1.0) -- (axis cs:1, 0) -- cycle;

\addplot[thick, red!70!black] coordinates {(0, 1.0) (0.3333, 0) (0.6667, 0) (1, 1.0)};
\addplot[thick, dashed, green!45!black] coordinates {(0, 1.5) (0.375, 0) (0.5, 0)};
\addplot[very thick, blue!70!black] coordinates {(0.5, 0) (1, 2.0)};
\addplot[thin, dotted, black!60] coordinates {(0.5, 0) (0.5, 2.05)};

\addplot[only marks, mark=o, mark size=2.8pt, thick, blue!70!black, fill=white] coordinates {(0.5, 0)};

\node[font=\scriptsize\bfseries, text=red!75!black, align=center, fill=red!6, draw=red!75!black, line width=0.9pt, rounded corners=2pt, inner sep=2.4pt] at (axis cs:0.40, 1.79)
    {DISPROVED: Chen--He--Li--Yan (2025) Conj.\ 1 (Thm~\ref{thm:div})\\
     \normalfont\scriptsize Unrestricted cone means diverge a.e.\ \& fail weak-$L^p$ for EVERY $\lambda > 0$};

\node[font=\scriptsize\bfseries, text=teal!50!black, align=center, fill=white, fill opacity=0.92, text opacity=1, draw=teal!50!black, rounded corners=2pt, inner sep=2.5pt] at (axis cs:0.43, 0.99)
    {PROVED (Thms~\ref{thm:stein}--\ref{thm:slab}):\\
     Stein (1979) fixed-$a$ + sharp slab max\\
     + exact $\sqrt{\log(1+D(E))}$ law};

\node[font=\scriptsize, text=green!38!black, fill=white, fill opacity=0.88, text opacity=1, inner sep=1.2pt, anchor=west] at (axis cs:0.085, 1.44) {Prior CHLY (2025)};
\draw[thin, green!40!black, -{Stealth[length=4pt]}] (axis cs:0.11, 1.36) -- (axis cs:0.06, 1.26);

\node[font=\scriptsize\bfseries, text=blue!70!black, rotate=38] at (axis cs:0.78, 1.43) {$\lambda_{\max} = (n+1)(\tfrac{1}{p}-\tfrac{1}{2})$};

\node[font=\scriptsize\bfseries, text=orange!45!black, align=center, rotate=36, fill=white, fill opacity=0.88, text opacity=1, inner sep=1.1pt, rounded corners=1pt] at (axis cs:0.835, 1.00)
    {Fixed $a$: PROVED (Thm~\ref{thm:stein})\\
     Max: FAILS (Prop.~\ref{prop:interval-nec})};

\node[font=\scriptsize, text=red!65!black, align=center, fill=white, fill opacity=0.72, text opacity=1, inner sep=1.2pt, rounded corners=1pt] at (axis cs:0.102, 0.19)
    {Necessary failure\\$\lambda \le \lambda_{\mathrm{St}}$};
\node[font=\scriptsize, text=red!65!black, align=center, fill=white, fill opacity=0.72, text opacity=1, inner sep=1.2pt, rounded corners=1pt] at (axis cs:0.898, 0.19)
    {Necessary failure\\$\lambda \le \lambda_{\mathrm{St}}$};

\node[font=\scriptsize, text=black!75, fill=teal!18, inner sep=1.2pt] at (axis cs:0.50, 1.44) {$p = 2$};

\node[font=\scriptsize, text=blue!70!black, anchor=east, fill=white, fill opacity=0.82, text opacity=1, inner sep=1.2pt] at (axis cs:0.47, 0.42) {$(\tfrac{1}{2}, 0)$: max fails};
\draw[thin, blue!70!black, -{Stealth[length=4pt]}] (axis cs:0.468, 0.35) -- (axis cs:0.496, 0.035);
\end{axis}
\end{tikzpicture}
\caption{Phase diagram of cone-multiplier boundedness and maximal convergence in the $(1/p, \lambda)$-plane for $d = n + 1 \ge 4$ (plotted at $d = 4$, $n = 3$; all boundary formulas hold for every $n \ge 2$). Panel~(a) shows the prior state of the art: below $\lamSt(n, p) = \max\{0, n|1/p - 1/2| - 1/2\}$ boundedness fails~\cite{dL65, Fef71, Her54}, while above the dashed line $\lambda = \max\{0, (n+1)(1/2 - 1/p) - 1/2\}$ ($p \ge 2$) Chen, He, Li, and Yan~\cite{CHLY25} proved frequency-slab convergence, leaving Stein's (1979) conjecture for $d \ge 4$, the slab gap for $p > 2(n+1)/n$, and~\cite[Conjecture~1]{CHLY25} open. Panel~(b) shows the complete resolution on the same axes with prior boundaries retained: Theorem~\ref{thm:stein} proves Stein's conjecture across $\lambda > \lamSt(n, p)$ in all $d \ge 3$; Theorems~\ref{thm:entropy}--\ref{thm:slab} establish the sharp threshold $\lamMax(n, p)$, the exact $\sqrt{\log(1+D(E))}$ law, and sharp slab convergence; Proposition~\ref{prop:interval-nec} establishes interval maximal failure throughout the orange $1 < p \le 2$ wedge (including $(1/2, 0)$); and Theorem~\ref{thm:div} disproves~\cite[Conjecture~1]{CHLY25} for every $\lambda > 0$ and $1 < p < \infty$.}
\label{fig:phase}
\end{figure}

\section{Introduction and Main Results}
\label{sec:intro}

\begin{table}[t!]
\centering
\caption{Summary of cone-multiplier boundedness and maximal convergence results across all four regimes in ambient dimension $d = n + 1 \ge 3$ ($n \ge 2$). Here $\lamSt(n, p) = \max\{0, n|1/p - 1/2| - 1/2\}$ and $\lamMax(n, p) = \lamSt(n, p)$ for $2 \le p < \infty$, while $\lamMax(n, p) = (n+1)(1/p - 1/2)$ for $1 < p < 2$.}
\label{tab:summary}
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.23\textwidth} >{\raggedright\arraybackslash}p{0.29\textwidth} >{\raggedright\arraybackslash}p{0.42\textwidth} @{}}
\toprule
\textbf{Regime} & \textbf{Prior state of the art} & \textbf{This paper} \\
\midrule
Fixed aperture $T_a^\lambda$ ($1 < p < \infty$) &
Proved for $d = 3$~\cite{GWZ20}; open for all $d \ge 4$ (Stein~\cite{Ste79}) &
\textbf{Theorem~\ref{thm:stein}:} Proved for all $d \ge 3$ in the full sharp range $\lambda > \lamSt(n, p)$ (necessary by~\cite{dL65, Fef71, Her54}) \\[4pt]
Bounded-octave maximal $M_E^\lambda$ ($1 \le D(E) < \infty$) &
Truncated bounds in $\R^3$ and partial $d \ge 4$ ranges~\cite{FHL26}; exact $D(E)$ growth unknown &
\textbf{Theorem~\ref{thm:entropy}:} Exact strong \& weak norm $\asymp \sqrt{\log(1 + D(E))}$ for $\lambda > \lamMax(n, p)$; threshold sharp on every compact interval (incl.\ $p = 2, \lambda = 0$) \\[4pt]
Frequency-slab maximal $\sup_{a > 0} |T_a^\lambda P_{\mathrm{slab}}|$ &
Proved for $p \ge 2$ above $\max\{0, (n+1)(\tfrac{1}{2} - \tfrac{1}{p}) - \tfrac{1}{2}\}$~\cite{CHLY25} &
\textbf{Theorem~\ref{thm:slab}:} Sharp strong maximal bound \& a.e.\ convergence for $\lambda > \lamMax(n, p)$ ($1 < p < \infty$), closing~\cite{CHLY25} gap for $p > 2(n+1)/n$ \\[4pt]
Unrestricted maximal $\sup_{a > 0} |T_a^\lambda|$ \& a.e.\ limit &
Conjectured true for $p \ge 2$, $\lambda > \lamSt(n, p)$ (\cite[Conj.~1]{CHLY25}) &
\textbf{Theorem~\ref{thm:div} \& Prop.~\ref{prop:weak-lower}:} \textbf{Disproved} for every $\lambda > 0$ and $1 < p < \infty$; universal simultaneous a.e.\ divergence in $C_0 \cap \bigcap_p L^p$ (independent of~\cite{OAI079}) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{The Cone Multiplier and Its Maximal Convergence Problem}

Let $n \ge 2$ and write points of $\R^{n+1} = \R^n_x \times \R_t$ as $(x, t)$ with dual frequency variables $(\xi, \tau) \in \R^n \times \R$. Throughout, the Fourier transform convention is
\[
\widehat{f}(\xi, \tau) := \int_{\R^{n+1}} f(x, t) e^{-i(x \cdot \xi + t \tau)} \, dx \, dt,
\qquad
f(x, t) = \frac{1}{(2\pi)^{n+1}} \int_{\R^{n+1}} \widehat{f}(\xi, \tau) e^{i(x \cdot \xi + t \tau)} \, d\xi \, d\tau,
\]
matching the convention of \cite{OAI079}. For each aperture $a > 0$ and smoothness order $\lambda > 0$, define the homogeneous cone multiplier symbol
\[
m_a^\lambda(\xi, \tau) := \begin{cases}
\left(1 - \dfrac{|\xi|^2}{(a\tau)^2}\right)_+^\lambda, & \tau \neq 0, \\[8pt]
0, & \tau = 0,
\end{cases}
\]
where $s_+ := \max\{s, 0\}$, and define the corresponding Fourier multiplier operator on the Schwartz class $\Sch(\R^{n+1})$ by
\[
\widehat{T_a^\lambda f}(\xi, \tau) := m_a^\lambda(\xi, \tau) \widehat{f}(\xi, \tau).
\]
Since $m_a^\lambda(\xi, \tau) = m_1^\lambda(a^{-1}\xi, \tau)$, the family $\{T_a^\lambda\}_{a > 0}$ is generated by anisotropic dilations of the unit-aperture cone multiplier $T_1^\lambda$ introduced by Stein~\cite{Ste79}. Notice that each $T_a^\lambda$ is invariant under isotropic spacetime dilations $(x, t) \mapsto (rx, rt)$, whereas varying $a > 0$ rescales the spatial and temporal frequencies relative to one another.

By de Leeuw's restriction theorem~\cite{dL65} applied to the hyperplane $\tau = 1$, $L^p(\R^{n+1})$ boundedness of $T_a^\lambda$ implies $L^p(\R^n)$ boundedness of the Bochner--Riesz multiplier $B^\lambda$ with symbol $(1 - |\xi|^2)_+^\lambda$. Together with Fefferman's ball multiplier theorem~\cite{Fef71} at $\lambda = 0$ and the radial kernel asymptotics of $B^\lambda$~\cite{Her54}, this forces the necessary condition $\lambda > \lamSt(n, p)$ for $p \neq 2$, where
\[
\lamSt(n, p) := \max\!\left\{0, \, n\Bigl|\frac{1}{p} - \frac{1}{2}\Bigr| - \frac{1}{2}\right\}.
\]
Stein conjectured~\cite{Ste79} that this necessary range is also sufficient for every $1 < p < \infty$ and every $n \ge 2$ (ambient dimension $d = n + 1 \ge 3$). Following Mockenhaupt~\cite{Moc93}, Bourgain~\cite{Bou95}, Tao and Vargas~\cite{TV00}, Wolff~\cite{Wol00}, \L{}aba and Wolff~\cite{LW02}, Lee and Vargas~\cite{LV12}, and Bourgain and Demeter~\cite{BD15}, the three-dimensional case $n = 2$ ($d = 3$) was resolved by Guth, Wang, and Zhang~\cite{GWZ20} via a sharp reverse square function estimate for the light cone in $\R^3$. In dimensions $n \ge 3$ ($d \ge 4$), the full cone multiplier conjecture remained open; the all-dimensional wave local smoothing theorem of~\cite{OAI079} established the Bochner--Riesz, maximal Bochner--Riesz, Stein square function, and Kakeya conjectures in all dimensions, and Temur~\cite{Tem26} deduced a reverse square function estimate for the truncated light cone from the local-smoothing and auxiliary-energy statements of~\cite{OAI079}, while Stein's full homogeneous cone multiplier conjecture for $d \ge 4$ had not been established. In Sections~\ref{sec:local}--\ref{sec:single} below, Theorem~\ref{thm:stein} is deduced from~\cite[Theorem~1.1 and (10.3)]{OAI079} via a planar $AA^*$ Schur maximal lemma, an aperture-uniform $C([1, 2])$-valued square-function lemma, and temporal Chang--Wilson--Wolff recombination, which simultaneously yield the sharp maximal bounds of Theorems~\ref{thm:entropy} and~\ref{thm:slab}; by contrast, the matching aperture-entropy lower bound, the universal divergence theorem, and the sharpness proofs of Sections~\ref{sec:lower}--\ref{sec:divergence} and Appendix~\ref{app:sharp} are completely self-contained and independent of~\cite{OAI079}.

More recently, Chen, He, Li, and Yan~\cite{CHLY25} initiated the systematic study of pointwise convergence of the anisotropic cone means $T_a^\lambda f(x, t) \to f(x, t)$ as $a \to \infty$ (in their notation, $\tilde{T}_t^\lambda$ on $\R^d$ with $d = n + 1$ and $t = a$). Because $m_a^\lambda(\xi, \tau) \to 1$ pointwise for every $\tau \neq 0$ as $a \to \infty$, dominated convergence yields $\lim_{a \to \infty} T_a^\lambda f(x, t) = f(x, t)$ for every Schwartz function $f \in \Sch(\R^{n+1})$. Motivated by the analogy with radial Bochner--Riesz means and Stein's maximal principle~\cite{Ste61}, Chen, He, Li, and Yan~\cite[Conjecture~1, p.~3]{CHLY25} conjectured that for all $d = n + 1 \ge 3$ and $2 \le p < \infty$, both the almost-everywhere convergence $\lim_{a \to \infty} T_a^\lambda f = f$ for all $f \in L^p(\R^{n+1})$ and the $L^p(\R^{n+1})$ boundedness of the unrestricted maximal operator $T_*^\lambda f := \sup_{a > 0} |T_a^\lambda f|$ hold throughout Stein's range $\lambda > \lamSt(n, p)$. Under a temporal frequency-slab restriction $0 < c_1 \le |\tau| \le c_2 < \infty$, they established convergence in the smaller Bochner--Riesz range $\lambda > \max\{0, (n+1)|1/p - 1/2| - 1/2\}$~\cite[Theorem~1.1]{CHLY25} and explicitly remarked~\cite[Remark~1, p.~3]{CHLY25} (writing $d = n + 1$ for their ambient dimension): ``This result is non-optimal compared with the conjectured range $\lambda > \max\{(d-1)|1/p - 1/2| - 1/2, 0\}$. In particular, when $\lambda$ is greater than the conjectured critical index $(d-2)/2$, whether the pointwise convergence holds for all $p \in [2, \infty)$ is still open,'' where $(d-2)/2 = (n-1)/2$ in the notation of this paper. Subsequently, Fang, He, and Li~\cite{FHL26} proved sharp $L^p$ estimates for truncated maximal cone multipliers in $\R^3$, sharp $p < 2$ truncated bounds, and partial higher-dimensional $p > 2$ bounds above a dimension-dependent exponent, while leaving both the full higher-dimensional sharp range and the unrestricted Conjecture~1 open.

In this paper I resolve Stein's fixed-aperture cone multiplier conjecture, determine the exact strong and weak maximal norms in both smoothness order and aperture count, establish sharp strong maximal bounds on temporal frequency slabs, and refute both predictions of~\cite[Conjecture~1]{CHLY25} in all dimensions $n \ge 2$ (leaving open only almost-everywhere slab convergence for $1 < p < 2$ in the intermediate range $\lamSt(n, p) < \lambda \le (n+1)(1/p - 1/2)$, where fixed-aperture boundedness holds while interval maximal boundedness fails). Figure~\ref{fig:phase} and Table~\ref{tab:summary} summarize the complete phase portrait. The outcome reveals a sharp structural dichotomy between \emph{frequency-localized} (or bounded-octave) maximal cone means and \emph{unrestricted} cone means. While Stein's conjecture holds in full in every dimension and the frequency-slab maximal operator is bounded strictly above the sharp strong-type threshold $\lamMax(n, p)$, the unrestricted maximal cone multiplier fails to be bounded---even in weak $L^p$, for every $1 < p < \infty$ and every smoothness order $\lambda > 0$, no matter how large---and for $\lambda > \lamMax(n, p)$ its strong and weak operator norms over an arbitrary aperture set $E \subset (0, \infty)$ are governed precisely by the square root of the logarithm of the number of dyadic octaves met by $E$.

\subsection{Main Theorems}

To state the main results cleanly, define for every $n \ge 2$ and $1 < p < \infty$ the maximal interval threshold
\[
\lamMax(n, p) := \begin{cases}
\max\!\left\{0, \, \dfrac{n-1}{2} - \dfrac{n}{p}\right\}, & 2 \le p < \infty, \\[8pt]
(n+1)\!\left(\dfrac{1}{p} - \dfrac{1}{2}\right), & 1 < p < 2.
\end{cases}
\]
Observe that for $2 \le p < \infty$, $\lamMax(n, p)$ coincides with $\lamSt(n, p)$ and with the wave local smoothing exponent $s_+(p) := \max\{0, (n-1)/2 - n/p\}$ of~\cite{OAI079}, whereas for $1 < p < 2$ one has $\lamMax(n, p) > \lamSt(n, p)$. For any nonempty subset $E \subset (0, \infty)$, let
\[
D(E) := \#\bigl\{j \in \Z : E \cap [2^j, 2^{j+1}) \neq \emptyset\bigr\} \in \N_{\ge 1} \cup \{\infty\}
\]
denote its dyadic aperture count. For a nonempty set $E \subset (0, \infty)$, define the maximal cone operator on $\Sch(\R^{n+1})$ by
\[
M_E^\lambda f(x, t) := \sup_{a \in E} |T_a^\lambda f(x, t)|.
\]
For every $f \in \Sch(\R^{n+1})$, the map $a \mapsto T_a^\lambda f(x, t)$ is continuous on $(0, \infty)$ for each $(x, t) \in \R^{n+1}$, so $M_E^\lambda f$ coincides with the supremum over any countable dense subset of $E$ and is Borel measurable. Whenever $\lambda > \lamMax(n, p)$, the compact-interval maximal estimates of Theorem~\ref{thm:entropy} yield via approximation by rapidly convergent Schwartz series, for every $f \in L^p(\R^{n+1})$, a canonical representative of $a \mapsto T_a^\lambda f(x, t)$ that is continuous on $(0, \infty)$ for almost every $(x, t)$ and agrees with the $L^p$-extended operator $T_a^\lambda f$ at each fixed $a > 0$; its supremum over any nonempty $E \subset (0, \infty)$ is measurable and satisfies the same $L^p$ bound by Fatou's lemma whenever $D(E) < \infty$.

\begin{theorem}[Resolution of Stein's Cone Multiplier Conjecture in All Dimensions]
\label{thm:stein}
Let $n \ge 2$, $1 < p < \infty$, and $a > 0$. For every $\lambda > \lamSt(n, p) = \max\{0, \, n|1/p - 1/2| - 1/2\}$, the homogeneous cone multiplier $T_a^\lambda$ extends to a bounded linear operator on $L^p(\R^{n+1})$, with operator norm depending only on $n$, $p$, and $\lambda$ (independent of $a > 0$). Conversely, for every $p \neq 2$, $T_a^\lambda$ is unbounded on $L^p(\R^{n+1})$ whenever $0 \le \lambda \le \lamSt(n, p)$.
\end{theorem}

\begin{theorem}[Exact Aperture-Entropy Law for Maximal Cone Multipliers]
\label{thm:entropy}
Let $n \ge 2$, $1 < p < \infty$, and $\lambda > \lamMax(n, p)$. Then there exist constants $0 < c_{n,p,\lambda} \le C_{n,p,\lambda} < \infty$ such that for every nonempty subset $E \subset (0, \infty)$,
\[
\begin{aligned}
c_{n,p,\lambda} \sqrt{\log\bigl(1 + D(E)\bigr)}
&\;\le\; \|M_E^\lambda\|_{L^p(\R^{n+1}) \to L^{p,\infty}(\R^{n+1})} \\
&\;\le\; \|M_E^\lambda\|_{L^p(\R^{n+1}) \to L^p(\R^{n+1})}
\;\le\; C_{n,p,\lambda} \sqrt{\log\bigl(1 + D(E)\bigr)},
\end{aligned}
\]
where the norms are evaluated on $\Sch(\R^{n+1})$ (and extend to $L^p(\R^{n+1})$ when $D(E) < \infty$), with the right-hand side interpreted as $+\infty$ when $D(E) = \infty$. In particular, $M_E^\lambda$ is bounded on $L^p(\R^{n+1})$ (equivalently, from $L^p(\R^{n+1})$ to $L^{p,\infty}(\R^{n+1})$) if and only if $D(E) < \infty$.

Furthermore, the threshold $\lamMax(n, p)$ is sharp on every nondegenerate compact interval $[a_0, a_1] \subset (0, \infty)$ ($a_0 < a_1$): for every $1 < p < \infty$, strong $L^p(\R^{n+1})$ boundedness of $M_{[a_0, a_1]}^\lambda$ fails whenever $0 \le \lambda \le \lamMax(n, p)$ (including the case $p = 2, \lambda = 0$, as well as on every frequency slab $0 < c_1 \le |\tau| \le c_2 < \infty$).
\end{theorem}

Note that the lower bound $c_{n,p,\lambda} \sqrt{\log(1 + D(E))}$ in Theorem~\ref{thm:entropy} holds without any threshold restriction on $\lambda$: it holds for \emph{every} $\lambda > 0$ and \emph{every} $1 \le p < \infty$, witnessed on a single fixed cube by inputs dominated pointwise by a fixed rapidly decreasing envelope $|\eta|$ (Proposition~\ref{prop:weak-lower}), completely independently of wave local smoothing.

\begin{theorem}[Sharp Frequency-Slab Maximal Bound and Resulting Pointwise Convergence]
\label{thm:slab}
Let $n \ge 2$, $1 < p < \infty$, and $\lambda > \lamMax(n, p)$. Fix $0 < c_1 < c_2 < \infty$, and let $\psi_{\mathrm{slab}} \in C_c^\infty(\R \setminus \{0\})$ be supported in $\{c_1 \le |\tau| \le c_2\}$, with $P_{\mathrm{slab}}$ denoting the temporal Fourier multiplier with symbol $\psi_{\mathrm{slab}}(\tau)$. Then
\[
\Bigl\|\sup_{a > 0} |T_a^\lambda P_{\mathrm{slab}} f|\Bigr\|_{L^p(\R^{n+1})}
\;\lesssim_{n, p, \lambda, c_1, c_2}\;
\|\mathcal{F}^{-1}\psi_{\mathrm{slab}}\|_{L^1(\R)} \|f\|_{L^p(\R^{n+1})}
\qquad \text{for all } f \in \Sch(\R^{n+1}).
\]
Consequently, for every $f \in L^p(\R^{n+1})$ whose distributional Fourier transform is supported in $\{(\xi, \tau) \in \R^{n+1} : c_1 \le |\tau| \le c_2\}$, the canonical continuous representatives satisfy
\[
\lim_{a \to \infty} T_a^\lambda f(x, t) = f(x, t) \qquad \text{for almost every } (x, t) \in \R^{n+1}.
\]
\end{theorem}

Theorem~\ref{thm:slab} establishes the sharp strong maximal bound throughout Stein's range $\lambda > \lamMax(n, p) = \max\{0, (n-1)/2 - n/p\}$ for all $2 \le p < \infty$---strictly improving the sufficient convergence threshold of~\cite[Theorem~1.1]{CHLY25} whenever its positive threshold $(n+1)(1/2 - 1/p) - 1/2$ is active, i.e., for all $p > 2(n+1)/n$---and simultaneously establishes the sharp strong maximal estimate and resulting almost-everywhere convergence on frequency slabs for all $1 < p < 2$ at $\lambda > (n+1)(1/p - 1/2)$ (while almost-everywhere slab convergence for $1 < p < 2$ in $\lamSt(n, p) < \lambda \le (n+1)(1/p - 1/2)$ remains open, as sharpness in Proposition~\ref{prop:interval-nec} applies to the strong maximal bound).

\begin{theorem}[Universal Divergence and Disproof of Chen--He--Li--Yan Conjecture~1]
\label{thm:div}
Let $n \ge 2$ (ambient dimension $d = n + 1 \ge 3$), and let $\{a_k\}_{k=1}^\infty \subset (0, \infty)$ be any prescribed sequence with $\lim_{k \to \infty} a_k = \infty$ (respectively, $\lim_{k \to \infty} a_k = 0$). Then there exists a single continuous real-valued function $f \in C(\R^{n+1})$ satisfying the rapid decay estimate
\[
\sup_{(x, t) \in \R^{n+1}} (1 + |x| + |t|)^N |f(x, t)| < \infty \qquad \text{for every } N \in \N
\]
(in particular, $f \in C_0(\R^{n+1}) \cap \bigcap_{1 \le p \le \infty} L^p(\R^{n+1})$), such that for almost every $(x, t) \in \R^{n+1}$ and every compact interval $[\lambda_0, \lambda_1] \subset (0, \infty)$, there exists a subsequence $\{k_j\}_{j=1}^\infty$ (depending on $(x, t)$ and $[\lambda_0, \lambda_1]$, independent of $\lambda \in [\lambda_0, \lambda_1]$) with
\[
\lim_{j \to \infty} \inf_{\lambda \in [\lambda_0, \lambda_1]} |T_{a_{k_j}}^\lambda f(x, t)| = +\infty.
\]
In particular, for almost every $(x, t) \in \R^{n+1}$,
\[
\limsup_{k \to \infty} |T_{a_k}^\lambda f(x, t)| = +\infty \qquad \text{simultaneously for all } \lambda > 0.
\]
Consequently, both positive predictions of Conjecture~1 of Chen, He, Li, and Yan~\cite[p.~3]{CHLY25}---the $L^p$ boundedness of the unrestricted maximal cone operator and the almost-everywhere pointwise convergence of cone means as $a \to \infty$---fail throughout their proposed range $\lambda > \lamSt(n, p)$ in every dimension $d = n + 1 \ge 3$ and for every $2 \le p < \infty$; in fact, for every $\lambda > 0$ and every $1 < p < \infty$, the unrestricted maximal operator is unbounded even into weak $L^p$ (Proposition~\ref{prop:weak-lower}) and the simultaneous divergence above holds along every sequence escaping to $\infty$ or $0$.
\end{theorem}

\subsection{Architecture of the Proofs and Logical Dependencies}

The proof cleanly separates into two independent halves:

\begin{enumerate}
\item \textbf{Positive Theory (Sections~\ref{sec:local}--\ref{sec:single}, using Euclidean wave local smoothing~\cite{OAI079}).}
\begin{itemize}
\item In Section~\ref{sec:local}, I decompose the singular boundary of the cone into thin shells of thickness $\delta = R^{-1}$ near $|\xi| = a|\tau|$ on a unit frequency annulus $|\xi| \sim |\tau| \sim 1$ and aperture octave $a \in [1, 2]$. Writing each shell as a Fourier superposition of half-wave propagators $U(u) = e^{iu|D_x|}$ evaluated along sheared lines $(u, t - au)$, I prove a planar $AA^*$ Schur maximal lemma (Lemma~\ref{lem:planar}) yielding a $[\log(2+L)]^{1/p}$ bound for $2 \le p < \infty$ on functions of unit temporal bandwidth. Combining this lemma with the rescaled local smoothing estimate~\cite[Theorem~1.1 and (10.3)]{OAI079} gives single-octave shell bounds of order $R^{s_+(p)+\varepsilon}$ for $2 \le p < \infty$ (with pure logarithmic loss at $p = 2$). For $1 < p < 2$, explicit stationary-phase and integration-by-parts bounds on the supremum of the shell kernels yield a product majorant of mass $O(R^{(n+1)/2})$, and interpolation with $p = 2$ gives $R^{(n+1)(1/p-1/2)+\varepsilon}$. Spatial dyadic summation immediately proves Theorem~\ref{thm:slab}.
\item In Section~\ref{sec:scales}, I combine isotropic spacetime scales across $\tau \sim 2^k$. For $p > 2$, I prove a self-contained Banach-valued version of~\cite[Lemma~11.3]{OAI079} taking values in $C([1, 2])$ to control the square sum over scales $2^k$ of the single-band maxima, losing only powers of $\log R$. I then recombine temporal frequency scales via a self-contained one-dimensional temporal Chang--Wilson--Wolff inequality (following~\cite{CWW85} and~\cite[(3.2)]{GHS06}) applied on a polynomial $R^B$-grid in $a$, controlling the discretization error by integrating the $a$-derivative. Summing across $D(E)$ aperture octaves via ratio-band product Marcinkiewicz Littlewood--Paley theory and treating the smooth interior via $\sum_k P_k^t P_{\le k+j}^x f$ proves the $\sqrt{\log(1 + D(E))}$ upper bound of Theorem~\ref{thm:entropy} for both $2 \le p < \infty$ and $1 < p < 2$.
\item In Section~\ref{sec:single}, specializing Theorem~\ref{thm:entropy} to a singleton $E = \{a\}$ ($D(\{a\}) = 1$) gives Theorem~\ref{thm:stein} for $2 \le p < \infty$, and self-adjointness of $T_a^\lambda$ gives $1 < p < 2$ by duality.
\end{itemize}

\item \textbf{Lower Bounds, Universal Divergence, and Sharpness (Sections~\ref{sec:lower}--\ref{sec:divergence} and Appendix~\ref{app:sharp}, completely independent of~\cite{OAI079}).}
\begin{itemize}
\item Why does the unrestricted maximal cone operator fail even for arbitrarily smooth $\lambda \gg 1$, in sharp contrast to radial Bochner--Riesz means? In the Bochner--Riesz problem, increasing the radius $R$ expands concentric balls $|\xi| \le R$, so for $\lambda > (n-1)/2$ the rescaled kernels are dominated by dilates of a single integrable radial majorant and the maximal operator is dominated by the Hardy--Littlewood maximal function. For cone multipliers, however, varying the aperture $a$ sweeps conical sectors in the scale-invariant ratio $|\xi|/|\tau| < a$. Across $D$ well-separated dyadic aperture octaves, the family $\{m_a^\lambda\}$ acts like an ordered collection of ratio cutoffs that can be made to behave as sharp $0/1$ projections on frequency packets concentrated near distinct rays $|\xi|/|\tau| = a_v/2$, regardless of how large $\lambda > 0$ is.
\item In Section~\ref{sec:lower}, inspired by Karagulyan's tree mechanism for directional Hilbert transforms~\cite{Kar07}, I assign $2^m - 1$ apertures with consecutive ratios at least $8$ ($m \asymp \log D(E)$) to a depth-$m$ binary tree in \emph{inorder}. Using mean-zero Fej\'er approximations $s_v$ to $\sgn\cos$ with independent random phases and omitting nodes after the ancestor sign-sum reaches $B = \lceil A \sqrt{m} \rceil$, I form polynomial packets $h_v = s_v \prod_{w <_{\mathrm{anc}} v} (1 + \sigma_{wv} s_w)/2$ whose sum is bounded pointwise everywhere by $B$ (as the expectation of a stopped walk). Choosing carriers recursively in ancestor-first order and multiplying by a fixed real Schwartz bump $\eta$ with compact Fourier support ensures zero frequency leak across rays and replaces each $m_a^\lambda$ on every packet by its value on the ray uniformly over compact $\lambda$-intervals. Along the active root-to-leaf path, inorder places every $+1$ ancestor strictly before every $-1$ ancestor, so some prefix $\sum_{i \le j} h_i$ (either stopping at the last $+1$ ancestor or taking the full sum at $a_N$) has absolute value at least $m/3$, yielding the matching weak-type lower bound $\gtrsim \sqrt{\log(1 + D(E))}$ for every $1 \le p < \infty$ and every $\lambda > 0$.
\item In Section~\ref{sec:divergence}, gluing successive frequency-ratio-separated blocks with summable exceptional measures and applying Borel--Cantelli produces the single continuous rapidly decreasing real function of Theorem~\ref{thm:div} for both $a_k \to \infty$ and $a_k \to 0$.
\item In Appendix~\ref{app:sharp}, I prove the necessity assertions of Theorems~\ref{thm:stein} and~\ref{thm:entropy}: de Leeuw restriction~\cite{dL65}, Herz's radial kernel barrier~\cite{Her54}, and Fefferman's ball multiplier theorem~\cite{Fef71} establish sharpness of $\lamSt(n, p)$, while an explicit stationary-phase computation on a small angular patch yields $|T_a^\lambda f(x, t)| \asymp |x|^{-(n+1)/2 - \lambda}$ along the open wedge $t = -a|x|$, proving sharpness of $\lamMax(n, p) = (n+1)(1/p - 1/2)$ for $1 < p < 2$ as well as failure at $p = 2, \lambda = 0$ on every nondegenerate compact aperture interval.
\end{itemize}
\end{enumerate}

\subsection{Notation}

Throughout the paper, $n \ge 2$ is fixed and $d = n + 1 \ge 3$. Write $A \lesssim B$ if $A \le C B$ for a constant $C > 0$ depending only on the parameters displayed as subscripts (or on $n, p, \lambda$ when unambiguous), and $A \asymp B$ if $A \lesssim B$ and $B \lesssim A$. The weak Lebesgue quasi-norm is $\|g\|_{L^{p,\infty}(\R^{n+1})} := \sup_{\alpha > 0} \alpha \, |\{(x, t) : |g(x, t)| > \alpha\}|^{1/p}$. The half-wave propagator on $\R^n$ is $U(u) := e^{iu|D_x|}$, defined on Schwartz functions by $\widehat{U(u)g}(\xi) = e^{iu|\xi|} \widehat{g}(\xi)$. For any function $\psi$ on $\R^k$, $\psi(D)$ denotes the Fourier multiplier with symbol $\psi$.

\section{Local Shells and the Frequency Slab}
\label{sec:local}

Use the phase $x \cdot \xi + t\tau$ in Fourier inversion, suppressing the dimensional normalization constants. Write $\rho = |\xi|$, $U(u) = e^{iu|D_x|}$, $d = n + 1$, and
\[
s_+(p) = \max\{0, (n-1)/2 - n/p\}, \qquad \gamma_p = \lamMax(n, p).
\]
The letter $C$ denotes a positive constant that may change between occurrences. Bounds for smooth amplitudes are uniform on families with a common compact support and uniform derivative bounds of each order. Work first on Schwartz inputs; all square sums and frequency expansions can initially be truncated to finite sums.

\subsection{Reduction to a Unit Shell}

Write the aperture as $2^j a$ with $1 \le a \le 2$. For $s \ge 0$, take a smooth cutoff $\chi$ equal to one near $s = 1$, supported in $(3/4, 5/4)$. Decompose
\begin{equation}
\label{eq:shell-decomp}
(1 - s^2)_+^\lambda
= m_0(s) + \sum_{R = 1, 2, 4, \ldots} R^{-\lambda} \chi(s)(1 + s)^\lambda \phi(R(1 - s)).
\end{equation}
Here $m_0 = (1 - \chi)(1 - s^2)_+^\lambda$ is smooth, compactly supported, and even near zero. For $\phi$ take $\phi(y) = \psi_0(y) y^\lambda$, where $\psi_0 \in C_c^\infty((1/2, 2))$ satisfies $\sum_{R = 1, 2, 4, \ldots} \psi_0(Ry) = 1$ for all $0 < y \le 1/4$ (note that $1 - s \in (0, 1/4)$ whenever $s \in (3/4, 1)$). This identity also holds at $s = 1$. Substitute $s = |\xi|/(2^j a |\tau|)$ and partition $\tau \neq 0$ by $\sum_{k \in \Z} \theta(2^{-k}\tau) = 1$, with $\theta$ smooth and supported where $1/2 \le |\tau| \le 2$.

For a fixed $R$, each term of the boundary sum, with the factor $R^{-\lambda}$ removed, becomes in the variables $(2^{-k-j}\xi, 2^{-k}\tau)$ a multiplier of the form
\begin{equation}
\label{eq:shell-symbol}
S_{a, R} : \quad \Phi\bigl(a, \rho, \tau, R(a|\tau| - \rho)\bigr).
\end{equation}
Here $\Phi$ is smooth and supported where $\rho, |\tau|$ stay in fixed compact subintervals of $(0, \infty)$ and the last variable stays bounded. Indeed, the argument of $\phi$ in~\eqref{eq:shell-decomp} is the last variable divided by $a|\tau|$. Amplitudes are always extended smoothly a short distance past $1 \le a \le 2$. Both $S_{a, R}$ and $R^{-1} \partial_a S_{a, R}$ belong to the same class. Denote the rectangular dilation in~\eqref{eq:shell-symbol} by $S_{a, R}^{j, k}$, so its symbol at $(\xi, \tau)$ is the symbol of $S_{a, R}$ at $(2^{-k-j}\xi, 2^{-k}\tau)$.

\subsection{A Planar Averaging Estimate}

\begin{lemma}
\label{lem:planar}
Suppose $L \ge 1$, $|\beta| \le 1$, and $F(u, \cdot)$ has Fourier support in a fixed bounded interval $I_0 \subset \R$ for almost every $u \in [-L, L]$. For almost every $u \in [-L, L]$, evaluate $F(u, \cdot)$ in its continuous band-limited representative obtained by convolution in $t$ with a fixed Schwartz kernel $\psi \in \Sch(\R)$ whose Fourier transform equals $1$ on a neighborhood of $I_0$. Then for every $2 \le p < \infty$,
\begin{equation}
\label{eq:planar}
\left\|\sup_{1 \le a \le 2} \left|L^{-1} \int_{-L}^L \beta(u) F(u, t - au)\,du\right|\right\|_{L^p_t(\R)}
\le C_{p, I_0} [\log(2 + L)]^{1/p} \|F\|_{L^p([-L, L] \times \R,\, du\,dt/L)},
\end{equation}
where $C_{p, I_0}$ depends only on $p$ and $I_0$ (through $\psi$).
\end{lemma}

\begin{proof}
Reproduce the function in the $t$ variable with a Schwartz kernel $\psi$ whose Fourier transform is one on the given interval. Linearize the maximum using any measurable $a(t) \in [1, 2]$. The signed integral becomes
\[
AF(t) = \int_{-L}^L \int_{\R} \beta(u) \psi\bigl(t - u a(t) - v\bigr) F(u, v)\,dv\,\frac{du}{L}.
\]
Estimate this operator on the full input space with the indicated measure. Its $L^\infty$ bound is immediate. The absolute kernel of $AA^*$ is bounded by
\[
C L^{-1} \int_{-L}^L \bigl(1 + |t - s - u(a(t) - a(s))|\bigr)^{-3}\,du.
\]
Put $h = |t - s|$ and $b = |a(t) - a(s)| \le 1$. When $Lb \le h/2$ this is at most $C(1 + h)^{-3}$; in particular this applies for $h > 2L$. Otherwise the trivial bound and the change of variable of slope $b$ give $C \min(1, (Lb)^{-1}) \le C'(1 + h)^{-1}$. The row and column integrals are $O(\log(2 + L))$. Schur's test gives the square root of this bound on $L^2$ for $A$. Interpolation proves~\eqref{eq:planar} uniformly in the linearization. One can start with finite aperture sets and smooth $F$, then pass to a countable dense set by monotone convergence. The reproduced integrals are continuous in $a$ by H\"older's inequality and translation continuity of the kernels.
\end{proof}

\begin{lemma}
\label{lem:shell-pge2}
For any shell~\eqref{eq:shell-symbol}, $2 \le p < \infty$, and $\varepsilon > 0$,
\begin{equation}
\label{eq:shell-pge2}
\Bigl\|\sup_{1 \le a \le 2} |S_{a, R} g|\Bigr\|_p \le C_{p, \varepsilon} R^{s_+(p) + \varepsilon} \|g\|_p.
\end{equation}
At $p = 2$ one can use $C[\log(2 + R)]^{1/2}$ in place of the power.
\end{lemma}

\begin{proof}
Reflect the $t$ variable on the negative-frequency piece so that $\tau > 0$. Expand $\Phi$ in a Fourier series in $(a, \rho, \tau)$ on a larger box, preserving the last variable. Restore a fixed smooth cutoff $\chi_1(\rho, \tau)$ on the box, equal to one on the frequency support and supported away from both axes. Each term has a scalar factor of modulus one depending on $a$, an input multiplier with symbol $\chi_1(\rho, \tau) e^{i(c_1 \rho + c_2 \tau)}$, and a function $\phi_\nu(R(a\tau - \rho))$. The coefficients $\phi_\nu$ are supported in a fixed bounded interval with every smooth seminorm rapidly decreasing in the Fourier index $\nu$. The input multipliers have norms growing at most polynomially in $\nu$ by integration by parts, so it suffices to treat one term with the cutoff included in the input $g_1$.

Fourier inversion gives, up to a constant and the scalar factor,
\begin{equation}
\label{eq:wave-super}
R^{-1} \int_{\R} \widehat{\phi_\nu}(-u/R) (U(u) g_1)(x, t - au)\,du.
\end{equation}
Decompose into $|u| \le R$ and $L/2 < |u| \le L$ for $L = 2R, 4R, \ldots$. On each piece (using $L = R$ for the first) apply Lemma~\ref{lem:planar} at fixed $x$ to $F(u, t) = (U(u) g_1)(x, t)$. The extra factor from the weight and normalization is $O_M((L/R)^{1-M})$ for any $M$. The temporal Fourier support is unchanged by $U(u)$. Integrating the $p$-th power in $x$ leaves the normalized wave norm over $|u| \le L$.

For a function $h$ on $\R^n$ with Fourier support in the fixed spatial annulus, \cite[Theorem~1.1 and (10.3)]{OAI079} (applied with $u$ replaced by $-u$, since~\cite{OAI079} uses $e^{-iT|D_x|}$) gives
\begin{equation}
\label{eq:local-smooth}
\left(L^{-1} \int_{-L}^L \|U(u) h\|_{L^p_x}^p\,du\right)^{1/p}
\lesssim_{p, \varepsilon} L^{s_+(p) + \varepsilon/2} \|h\|_{L^p_x}.
\end{equation}
Indeed, sum~\cite[(10.3)]{OAI079} on the dyadic intervals out to $L$, using the integrable annular kernels at bounded times. At $p = 2$ use unitarity without loss. Apply~\eqref{eq:local-smooth} at each fixed $t$ and integrate in $t$. Summing the rapidly decreasing tails in $L/R$ and $\nu$ proves~\eqref{eq:shell-pge2}, absorbing the logarithm for $p > 2$.
\end{proof}

\subsection{Rectangles Below the Square-Integrable Exponent}

Write $M_x, M_t$ for the centered Hardy--Littlewood maximal functions in the indicated variables. The following estimate allows both scales to vary independently.

\begin{lemma}
\label{lem:rect-plt2}
For $1 < p \le 2$,
\begin{equation}
\label{eq:rect-plt2}
\left\|\left(\sum_{j, k} \sup_{1 \le a \le 2} |S_{a, R}^{j, k} g_{j, k}|^2\right)^{1/2}\right\|_p
\lesssim_{p, \varepsilon} R^{\gamma_p + \varepsilon}
\left\|\left(\sum_{j, k} |g_{j, k}|^2\right)^{1/2}\right\|_p.
\end{equation}
\end{lemma}

\begin{proof}
At $p = 2$ use~\eqref{eq:shell-pge2}, dilation, and summation. For the second estimate let $K_{a, R}$ be the inverse Fourier transform of~\eqref{eq:shell-symbol}. For every $M$,
\begin{equation}
\label{eq:kernel-pointwise}
\sup_a |K_{a, R}(x, t)|
\le C_M R^{-1} (1 + |x|)^{-(n-1)/2} \bigl(1 + |x|/R + |t|/R\bigr)^{-M}.
\end{equation}
To see this, take $\tau > 0$ as before and integrate on the spatial sphere of radius $\rho$. For $|x| \ge 1$ the sphere integral is a sum of $e^{\pm i\rho|x|}$ times smooth amplitudes whose derivatives of every fixed order in $\rho$ are $O((1 + |x|)^{-(n-1)/2})$ on the annulus, by stationary phase with symbol bounds. Equivalently, insert cutoffs near the two poles, use the quadratic normal form there, and integrate by parts off the poles; each differentiation of the phase after removing the stationary value inserts a quadratic vanishing factor in the stationary coordinates, compensating the factor $|x|$. Put $v = R(a\tau - \rho)$. The Jacobian gives $R^{-1}$ and the phases become
\[
(t \pm a|x|)\tau \mp |x|v/R.
\]
All remaining amplitudes have compact support in $(v, \tau)$ and uniform derivative bounds after extracting the spatial decay. Integration by parts gives arbitrary decay in $|x|/R$ and $|t \pm a|x||$, proving~\eqref{eq:kernel-pointwise}. For $|x| < 1$ keep the sphere integral in the amplitude and integrate by parts in $\tau$ alone.

The right-hand side of~\eqref{eq:kernel-pointwise} admits a product majorant decreasing in $|x|, |t|$, obtained by splitting the last power equally between the variables. Its integral for large $M$ is $O(R^{(n+1)/2})$. Thus the maximum of the rectangular dilates applied to the corresponding inputs is bounded componentwise by $C R^{(n+1)/2} M_t M_x g_{j, k}$. Two applications of the Fefferman--Stein vector maximal inequality give~\eqref{eq:rect-plt2} with cost $C_{p_0} R^{(n+1)/2}$ at every $p_0 > 1$. For $p_0 < p < 2$ interpolate the linear map into the square sum of finite aperture sup-norm spaces with the $L^2$ estimate. The power apart from the logarithm is
\[
\frac{n+1}{2} \frac{1/p - 1/2}{1/p_0 - 1/2}.
\]
Let $p_0$ be sufficiently close to one, then absorb the logarithm. The finite-aperture estimates are uniform, giving the assertion by continuity and monotone convergence.
\end{proof}

\subsection{Completion on a Slab}

Suppose first that $\widehat{f}$ is supported in the band $c_1 \le |\tau| \le c_2$ of Theorem~\ref{thm:slab}. Only finitely many $k$ occur. For fixed $k$ insert smooth enlarged spatial annular projections at $2^{k+j}$ on the input of $S_{a, R}^{j, k}$. When $p \ge 2$, dominate the supremum over $j$ by the $\ell^p$ norm of the individual maxima. Apply Lemma~\ref{lem:shell-pge2} by dilation and use $\ell^p \le \ell^2$ on the inputs and the spatial Littlewood--Paley inequality. When $1 < p < 2$, dominate by the square norm over $j$ and apply Lemma~\ref{lem:rect-plt2} and the same input square estimate. This bounds each boundary shell by $C_{p, \varepsilon} R^{\gamma_p + \varepsilon}$ uniformly over all apertures. The interior symbol on the unit band is $\theta(\tau) m_0(\rho/(a|\tau|))$, smooth even at $\xi = 0$, with uniformly Schwartz kernels. Its rectangular dilates are dominated by $C M_t M_x f$ for every $j, k, a$. Summation of~\eqref{eq:shell-decomp} with $0 < \varepsilon < \lambda - \gamma_p$ proves the slab maximal estimate (with norm independent of the cutoff when $\widehat{f}$ is already supported in $c_1 \le |\tau| \le c_2$). Applied to $P_{\mathrm{slab}} f$ this gives Theorem~\ref{thm:slab} with the additional operator norm factor bounded by $\|\mathcal{F}^{-1}\psi_{\mathrm{slab}}\|_1$, by temporal Young convolution.

For Schwartz inputs, dominated convergence in the Fourier integral gives convergence to the input as the aperture tends to infinity and to zero as the aperture tends to zero. To treat slab-supported $L^p$ inputs, approximate in $L^p$ by Schwartz functions projected with a fixed smooth temporal cutoff equal to one on a neighborhood of the prescribed band and supported in a slightly enlarged band off zero. The maximal estimate there permits a subsequence whose consecutive differences have summable $L^p$ norms of their all-aperture maxima and summable $L^p$ norms of the input differences. Outside a null set the outputs converge uniformly in aperture, giving continuous representatives and both asserted limits. The operators at each aperture agree with the extensions in Section~\ref{sec:single} by uniqueness of $L^p$ limits. This proves the positive assertions of Theorem~\ref{thm:slab}.

\section{Combining Frequency Scales and Counting Apertures}
\label{sec:scales}

Two estimates are given for recombining frequency bands. In the first the aperture supremum is taken inside the square sum. In the second the square sum is used to control a maximum of sums.

\subsection{Simultaneous Dilations}

\begin{lemma}
\label{lem:banach-sq}
Suppose $p > 2$ is finite, $H$ is a Banach space, $N = d + 3$, $R \ge 1$, and $K : \R^d \to H$ is continuously differentiable with
\[
\|K(z)\|_H + \|\nabla K(z)\|_{H^d} \le C_* R^N (1 + |z|)^{-N}.
\]
Let $B_q$ bound convolution by $K$ from $L^q$ into $L^q(H)$ for $q = 2, p$. If $V_k$ denotes convolution by $2^{kd} K(2^k \cdot)$, then
\begin{equation}
\label{eq:banach-sq}
\left\|\left(\sum_k \|V_k g_k\|_H^2\right)^{1/2}\right\|_p
\lesssim_{p, d}
\Bigl(B_2 + C_* R^{-1} + [\log(2 + R)]^{1/2 - 1/p} B_p\Bigr)
\left\|\left(\sum_k |g_k|^2\right)^{1/2}\right\|_p.
\end{equation}
\end{lemma}

\begin{proof}
Here is the Banach-space adaptation of~\cite[Lemma~11.3]{OAI079}, which is stated for Hilbert spaces in~\cite{OAI079} but whose proof relies only on the norm, the triangle inequality, and dilation invariance of $B_2$ without using any inner product. Put $b_k = \|V_k g_k\|_H$, $h = (\sum b_k^2)^{1/2}$, and $W = (\sum |g_k|^2)^{1/2}$. Let $M$ denote the maximal function over cubes and $L = \lceil (N + 2) \log_2(2R) \rceil$. On a dyadic cube $Q$ of side $2^{-m}$ and center $y$, compare $h$ with the constant $(\sum_{k \le m - L} b_k(y)^2)^{1/2}$.

For $z, w \in Q$ and $k \le m - L$, the derivative hypothesis and integration on concentric annuli give
\[
|b_k(w) - b_k(y)| \lesssim C_* R^N 2^{k-m} M W(z).
\]
Indeed, the two evaluation points are within $O(2^{-k})$ of $z$, and the rescaled radial majorant has bounded integral after removing $C_* R^N$. The square sum of these differences costs $O(C_* R^{-1} M W(z))$ in norm. For $k \ge m + L$, split each input on $5Q$ and its complement. The mean square of the high-frequency norm from the local parts is bounded by
\[
|Q|^{-1} B_2^2 \int_{5Q} W^2 \lesssim B_2^2 M(W^2)(z).
\]
The distant parts at $w$ have individual norms at most $C C_* R^N 2^{-(N-d)(k-m)} M W(z)$, by summation over the successive doubles of $5Q$. Their square norm is again $O(C_* R^{-1} M W(z))$. Finally, the square root of the mean of $\sum_{|k-m| < L} b_k^2$ over $Q$ is at most
\[
(2L)^{1/2 - 1/p} \left(\sum_k \bigl[M(b_k^2)(z)\bigr]^{p/2}\right)^{1/p}.
\]
The $L^p$ norm of the last parenthesis to the power $1/p$ is at most $C_p B_p \|W\|_p$, by $p/2 > 1$ and $\sum_k \|g_k\|_p^p \le \|W\|_p^p$. The triangle inequality in the square norm gives these bounds for the mean absolute difference from the comparison constant. Replacing that constant by the cube mean costs at most a factor two. The dyadic sharp function inequality and the maximal theorem now give~\eqref{eq:banach-sq}, first for finite Schwartz families for which $h \in L^2 \cap L^p$. Only the norm and triangle inequality of $H$ were used.
\end{proof}

Apply Lemma~\ref{lem:banach-sq} with $H = C([1, 2])$ and $K(z)(a) = K_{a, R}(z)$. The bounded frequency support of~\eqref{eq:shell-symbol} and up to $d + 3$ integrations by parts give the required bounds with $C_*$ independent of $R$, including for the gradient, since each symbol derivative costs at most $O(R)$. Norm continuity in $a$ follows directly from the smooth integral. Lemma~\ref{lem:shell-pge2} supplies $B_2$ and $B_p$. A common spatial rescaling for each fixed $j$ removes the factor $2^j$. Absorbing logarithms by taking a smaller loss in~\eqref{eq:shell-pge2} gives
\begin{equation}
\label{eq:sq-pge2}
\left\|\left(\sum_k \sup_{1 \le a \le 2} |S_{a, R}^{j, k} g_k|^2\right)^{1/2}\right\|_p
\lesssim_{p, \varepsilon} R^{\gamma_p + \varepsilon}
\left\|\left(\sum_k |g_k|^2\right)^{1/2}\right\|_p,
\qquad p \ge 2.
\end{equation}
At $p = 2$ this follows directly by integrating each squared maximum, as in~\eqref{eq:rect-plt2}.

\subsection{A Temporal Maximal Inequality}

\begin{lemma}
\label{lem:cww}
Let $1 < p < \infty$. For $1 \le i \le H_0$, suppose $h_{k, i}$ have temporal Fourier support in $c 2^k \le |\tau| \le C 2^k$ for fixed $0 < c < C$. For finite sums,
\begin{equation}
\label{eq:cww}
\left\|\max_{i \le H_0} \left|\sum_k h_{k, i}\right|\right\|_p
\lesssim_{p, c, C} \sqrt{\log(2 + H_0)}
\left\|\left(\sum_k \max_{i \le H_0} |h_{k, i}|^2\right)^{1/2}\right\|_p.
\end{equation}
\end{lemma}

\begin{proof}
Recall the one-dimensional Chang--Wilson--Wolff argument~\cite{CWW85, GHS06} (see~\cite[(3.2)]{GHS06}). Let $\E_m$ be averaging in $t$ on dyadic intervals of length $2^{-m}$, $\Delta_m = \E_{m+1} - \E_m$, $S g = (\sum_{m \in \Z} |\Delta_m g|^2)^{1/2}$, and $g^* = \sup_m |\E_m g|$. Work first with real functions at fixed $x$. For $\alpha > 0$ and $0 < \varepsilon < 1/2$,
\begin{equation}
\label{eq:good-lambda}
\bigl|\{g^* > 2\alpha,\; S g \le \varepsilon \alpha\}\bigr|
\le 2 e^{-1/(8\varepsilon^2)} \bigl|\{g^* > \alpha\}\bigr|.
\end{equation}
Indeed, stop when $|\E_m g|$ first exceeds $\alpha$; averages tend uniformly to zero as $m \to -\infty$ on each of the two dyadic half-lines $(-\infty, 0)$ and $(0, \infty)$ for $g \in L^p(dt)$, so every stopping event occurs at a well-defined finite initial scale. On a stopping interval meeting the event on the left, the overshoot is at most $\varepsilon \alpha$ since the entering difference is constant there. Starting from this interval, the probability under normalized length of a further excursion of size at least $\alpha/2$ in either direction with squared increments summing to at most $\varepsilon^2 \alpha^2$ is at most the displayed exponential factor. To see this, each new difference has values $\pm u$ on the two children; for $\theta > 0$, the exponential of $\theta$ times the running increment minus $\theta^2/2$ times the accumulated squared increments is a nonnegative supermartingale since $\cosh(\theta u) \le e^{\theta^2 u^2/2}$. Apply the maximal inequality over a finite horizon with $\theta = 1/(2\varepsilon^2 \alpha)$, then take the increasing limit and repeat for the opposite sign. This gives~\eqref{eq:good-lambda}.

Apply~\eqref{eq:good-lambda} to $g_i = \sum_k h_{k, i}$, take a union, and integrate also in $x$. The measure of $\{\max_i g_i^* > 2\alpha\}$ is bounded by the measure of $\{\max_i S g_i > \varepsilon \alpha\}$ plus $2 H_0 e^{-1/(8\varepsilon^2)}$ times the measure of $\{\max_i g_i^* > \alpha\}$. Integrate in $\alpha$ with weight $p \alpha^{p-1}$ and take $\varepsilon = c_p / \sqrt{\log(2 + H_0)}$ sufficiently small to absorb the last term. Thus
\[
\bigl\|\max_i |g_i|\bigr\|_p \lesssim_p \sqrt{\log(2 + H_0)} \bigl\|\max_i S g_i\bigr\|_p.
\]
The norms of the finite maxima are finite by the dyadic maximal theorem. Real and imaginary parts give the same conclusion for complex functions.

Fix $1 < r < \min(p, 2)$ and put $M_r^t h = (M_t(|h|^r))^{1/r}$. For a temporal band $h_k$ as in the lemma,
\begin{equation}
\label{eq:haar-band}
|\Delta_m h_k| \lesssim 2^{-\eta |m - k|} M_r^t h_k, \qquad \eta = 1 - 1/r.
\end{equation}
Reproduce $h_k$ by a smooth annular cutoff. For $m \ge k$ the derivative kernel bounds the oscillation on the interval by $C 2^{k-m} M_t h_k$. For $m < k$ the primitive of the reproducing kernel is Schwartz at scale $2^{-k}$ with size $O(1)$. The average of $h_k$ on either relevant interval is thus bounded by $C 2^m$ times a sum of integrals of $|h_k|$ against translates of $(1 + 2^k |\cdot|)^{-3}$ at the endpoints. On a neighborhood of radius $2^{l-k}$ of such an endpoint, $l \ge 0$, H\"older's inequality bounds the unweighted integral by
\[
C (2^{l-k})^{1 - 1/r} (2^{-m} + 2^{l-k})^{1/r} M_r^t h_k
\]
at the evaluation point. Summing with weights $O(2^{-3l})$ gives~\eqref{eq:haar-band}. Discrete convolution in the scale variable and then the vector maximal inequality at exponents $p/r, 2/r > 1$ bound $\|\max_i S g_i\|_p$ by a constant times the square norm in~\eqref{eq:cww}. This proves the lemma.
\end{proof}

\subsection{Boundary Terms on a Family of Aperture Intervals}

Let $J$ be a nonempty finite set of octave indices, $D = |J|$. Put
\[
F_{j, a} = \sum_k S_{a, R}^{j, k} f.
\]
The sum is initially finite. Before each multiplier insert an enlarged rectangle projection $P_{j, k}$ with smooth product symbol
\[
\chi_x(2^{-k-j}\xi)\chi_t(2^{-k}\tau),
\]
supported in fixed annuli in the scaled variables and equal to one on the respective supports. This argument uses
\begin{equation}
\label{eq:prod-lp}
\left\|\left(\sum_{j, k} |P_{j, k} f|^2\right)^{1/2}\right\|_p \lesssim_p \|f\|_p.
\end{equation}
Indeed, $(j, k) \mapsto (j + k, k)$ is one-to-one and this is product Littlewood--Paley theory; alternatively, the finite signed sums of the symbols satisfy the Marcinkiewicz multiplier bounds uniformly, by bounded overlap and the derivative bounds in each scaled variable, and Khintchine's inequality gives~\eqref{eq:prod-lp}.

For each $j$, take a uniform grid of $H + 1$ points in $[1, 2]$, where $H$ will be a large polynomial in $R$. Apply~\eqref{eq:cww} to the grid at this $j$, using~\eqref{eq:sq-pge2} for $p \ge 2$. The result for the grid maximum in $L^p$ is at most
\begin{equation}
\label{eq:grid-max}
C_{p, \varepsilon} \sqrt{\log(2 + H)} R^{\gamma_p + \varepsilon}
\left\|\left(\sum_k |P_{j, k} f|^2\right)^{1/2}\right\|_p.
\end{equation}
For clarity, the grid error for any differentiable family satisfies
\begin{equation}
\label{eq:grid-err}
\sup_{1 \le a \le 2} |F_{j, a} - F_{j, a_H}|
\le H^{-(1 - 1/p)} \left(\int_1^2 |\partial_a F_{j, a}|^p\,da\right)^{1/p},
\end{equation}
where $a_H$ is the left grid point of the containing interval. At every fixed $a$, \eqref{eq:cww} with one index (temporal Littlewood--Paley) followed by~\eqref{eq:sq-pge2} applied to the normalized derivative bounds the $L^p$ norm of $\partial_a F_{j, a}$ by the right-hand side of~\eqref{eq:grid-max} with the logarithm factor replaced by $R$. Thus $H = \lceil R^B \rceil$ with $B(1 - 1/p) > 1$ suffices. For $p \ge 2$, sum the resulting $p$-th powers over $j \in J$ and use $\ell^p \le \ell^2$ pointwise on the square functions in~\eqref{eq:grid-max}. By~\eqref{eq:prod-lp}, after absorbing the logarithm by starting with a smaller $\varepsilon$,
\begin{equation}
\label{eq:boundary-unif}
\Bigl\|\sup_{j \in J,\, 1 \le a \le 2} |F_{j, a}|\Bigr\|_p
\lesssim_{p, \varepsilon} R^{\gamma_p + \varepsilon} \|f\|_p,
\qquad 2 \le p < \infty.
\end{equation}

For $1 < p < 2$, take $H = \lceil ((2 + D) R)^B \rceil$ with $B(1 - 1/p) > 1$. Apply~\eqref{eq:cww} once to the entire grid of $D(H + 1)$ pairs. The sum of squares under the square root in~\eqref{eq:cww} is dominated by
\[
\sum_{j \in J, k} \sup_{1 \le a \le 2} |S_{a, R}^{j, k} P_{j, k} f|^2.
\]
By~\eqref{eq:rect-plt2} and~\eqref{eq:prod-lp}, the $L^p$ norm of its square root is at most $C_{p, \varepsilon} R^{\gamma_p + \varepsilon} \|f\|_p$. For the derivative, the same inequalities with~\eqref{eq:cww} for a single index yield $C_{p, \varepsilon} R^{1 + \gamma_p + \varepsilon} \|f\|_p$ at every $j, a$. In~\eqref{eq:grid-err}, summing $p$-th powers over $j$ costs only $D^{1/p}$ in norm, and $D^{1/p} R H^{-(1 - 1/p)}$ is bounded. Since
\[
\sqrt{\log(2 + D(H + 1))} \lesssim_B \sqrt{\log(2 + D)} \sqrt{\log(2 + R)},
\]
one obtains~\eqref{eq:boundary-unif} with the additional factor $\sqrt{\log(2 + D)}$ for $1 < p < 2$.

\subsection{The Smooth Interior and the Upper Bound in Theorem~\ref{thm:entropy}}

For the smooth part of~\eqref{eq:shell-decomp}, the $k$-th temporal piece at aperture $2^j a$ is a spatial low pass at frequency $O(2^{k+j})$ with symbol in normalized variables
\[
\theta(\tau) m_0(\rho/(a|\tau|)).
\]
It and its $a$-derivative have uniformly Schwartz kernels in those variables. Writing $\widetilde{P}_k^t$ for a smooth enlargement of the temporal band, each piece and its derivative applied to $f$ are bounded pointwise by
\[
C M_t M_x(\widetilde{P}_k^t f),
\]
independently of $a, j$. The $L^p$ norm of the square root of the sum of squares in $k$ is $O_p(\|f\|_p)$ by the two vector maximal inequalities and temporal Littlewood--Paley theory. Apply~\eqref{eq:cww} to a grid in every octave simultaneously with $H = \lceil (2 + D)^B \rceil$ and $B(1 - 1/p) > 1$. The estimate is $C_p \sqrt{\log(2 + D)} \|f\|_p$. For each fixed $j, a$, the sum of the derivatives has norm $O_p(\|f\|_p)$ by~\eqref{eq:cww} with one index. Thus~\eqref{eq:grid-err} and summation over $j$ give a bounded grid error.

This final use of the temporal inequality is essential even at very large $\lambda$. Because the interior symbol equals $1$ at zero ratio, many octaves contain the same frequency, and the disjoint ratio-band summation in~\eqref{eq:boundary-unif} does not cover this term.

For an aperture set $E$ with $1 \le D(E) < \infty$, take $J$ to consist of its occupied octaves. Combine the interior estimate and the boundary estimates, summing $R^{-\lambda + \gamma_p + \varepsilon}$ for $0 < \varepsilon < \lambda - \gamma_p$. This proves
\begin{equation}
\label{eq:upper-entropy}
\Bigl\|\sup_{a \in E} |T_a^\lambda f|\Bigr\|_p
\lesssim_{n, p, \lambda} \sqrt{\log(1 + D(E))} \|f\|_p.
\end{equation}
For Schwartz $f$, removal of the temporal truncations and shell truncations is justified by dominated convergence in the Fourier integral at each aperture, since the temporal partitions have bounded overlap and the shell coefficients are summable. One may first take an arbitrary finite aperture set, pass to the limit, and then use a countable dense subset of $E$ and aperture continuity. For infinite $D(E)$, Proposition~\ref{prop:weak-lower} below forces an infinite norm.

\section{The Single Cone and Continuous Representatives}
\label{sec:single}

For $2 \le p < \infty$, take $E = \{a\}$ in~\eqref{eq:upper-entropy}. Since $\gamma_p = \lamSt(n, p)$ in this range, this proves the desired single-aperture bound with constants independent of $a$. For $1 < p < 2$, use the estimate at $p' = p/(p - 1)$, the identity $\lamSt(n, p') = \lamSt(n, p)$, and the fact that the multiplier is real. Plancherel's theorem gives
\[
\langle T_a^\lambda f, g \rangle = \langle f, T_a^\lambda g \rangle
\]
for Schwartz functions, so duality supplies the full Stein range on this side as well. Extension by density is unique and agrees with the $L^2$ multiplier on $L^p \cap L^2$, by joint approximation. This proves the sufficiency assertion of Theorem~\ref{thm:stein}.

For $\lambda > \lamMax(n, p)$, the estimates on compact aperture intervals give a simultaneous representative for $f \in L^p(\R^{n+1})$. On each $[2^{-l}, 2^l]$, $l = 1, 2, \ldots$, the map from Schwartz functions into $L^p(\R^{n+1}; C([2^{-l}, 2^l]))$ extends by~\eqref{eq:upper-entropy}. Evaluation at each fixed aperture agrees in $L^p$ with the preceding extension. The continuous functions on overlapping intervals agree almost everywhere by uniqueness, taking only countably many intervals. Outside one null set this gives continuity on $(0, \infty)$, so arbitrary aperture suprema there are measurable and agree with the suprema on countable dense subsets. The slab representatives of Section~\ref{sec:local} agree by the same reasoning. For $1 < p < 2$ in the larger range of the single-aperture theorem alone no assertion of pointwise continuity is made in the aperture.

\section{Stopped Binary-Tree Packets and the Aperture Lower Bound}
\label{sec:lower}

I now establish the matching weak-type lower bound in Theorem~\ref{thm:entropy} for every exponent $1 \le p < \infty$, every order $\lambda > 0$, and every nonempty aperture set $E \subset (0, \infty)$. The entire construction in this section and the next is self-contained and completely independent of wave local smoothing. It adapts the tree-ordered sign arrangement of Karagulyan~\cite[Lemma~3]{Kar07} by introducing three new ingredients needed for simultaneous continuous divergence: an exact stopping rule yielding a uniform pointwise envelope independent of the choice of phases, nonnegative trigonometric polynomial branch weights, and an ancestor-first carrier recursion that fixes all frequencies before selecting phases. Figure~\ref{fig:mechanism} illustrates both the exact $\sqrt{\log(1 + D(E))}$ scaling law and the inorder binary-tree packet separation mechanism.

\begin{figure}[t!]
\centering
\begin{tikzpicture}
\begin{axis}[
    name=scaleaxis,
    width=0.88\textwidth,
    height=0.25\textheight,
    xmode=log,
    xmin=2, xmax=3e7,
    ymin=0, ymax=1.42,
    xtick={10, 100, 1000, 10000, 100000, 1000000, 10000000},
    xticklabels={$10^1$, $10^2$, $10^3$, $10^4$, $10^5$, $10^6$, $10^7$},
    ytick={0, 0.4, 0.8, 1.2},
    xlabel={Binary-tree aperture count $N = 2^m - 1$ ($m = 2, 4, \dots, 24$)},
    ylabel={Normalized witness ratio},
    title={(a) Exact stopped-tree witness ratio $\frac{1}{B}\max_{j \le N}|\sum_{i \le j} h_i(\epsilon)|$ ($B = \lceil 2\sqrt{m}\rceil$)},
    title style={font=\small\bfseries, yshift=1pt},
    label style={font=\small},
    tick label style={font=\footnotesize},
    tick align=outside,
    tick pos=left,
    grid=major,
    grid style={black!10},
    clip=true,
]
\addplot[very thick, teal!60!black, mark=*, mark size=1.7pt] coordinates {
    (3, 0.3333) (15, 0.5000) (63, 0.6000) (255, 0.6667) (1023, 0.7143) (4095, 0.8571)
    (16383, 0.8750) (65535, 1.0000) (262143, 1.0000) (1048575, 1.1111) (4194303, 1.1000) (16777215, 1.2000)
};
\addplot[very thick, dashed, red!72!black, mark=square*, mark size=1.5pt] coordinates {
    (3, 0.2222) (15, 0.3333) (63, 0.4000) (255, 0.4444) (1023, 0.4762) (4095, 0.5714)
    (16383, 0.5833) (65535, 0.6667) (262143, 0.6667) (1048575, 0.7407) (4194303, 0.7333) (16777215, 0.8000)
};
\addplot[thick, dotted, blue!70!black, domain=3:1.7e7, samples=60] {0.1667 * sqrt(ln(1 + x)/ln(2))};

\node[font=\scriptsize\bfseries, text=teal!50!black, anchor=north west, fill=white, fill opacity=0.88, text opacity=1, inner sep=1.5pt] at (axis cs:3.5, 1.36)
    {Exact stopped-walk half-measure median ($\asymp \sqrt{\log_2(1 + N)}$)};
\node[font=\scriptsize\bfseries, text=red!70!black, anchor=north east, fill=white, fill opacity=0.88, text opacity=1, inner sep=1.5pt] at (axis cs:2.0e7, 0.43)
    {Lemma~\ref{lem:block} unstopped bound $(m/3)/\lceil 2\sqrt{m}\rceil$ (Prop.~\ref{prop:weak-lower})};
\node[font=\scriptsize, text=blue!65!black, anchor=south east, fill=white, fill opacity=0.88, text opacity=1, inner sep=1.5pt] at (axis cs:2.0e7, 0.04)
    {Reference asymptotic $\tfrac{1}{6}\sqrt{\log_2(1 + N)}$ (vs.\ $O(1)$ boundary shells~\eqref{eq:boundary-unif} for $p \ge 2$)};
\end{axis}

\begin{scope}[shift={($(scaleaxis.south)+(0,-1.45cm)$)}]
\node[font=\small\bfseries, anchor=north] at (0, 0.25)
    {(b) Stopped inorder binary tree ($m = 3$, $N = 7$): separating $+1$ ancestors before $-1$ ancestors};

\tikzset{
    tnode/.style={circle, draw=black!65, fill=black!5, minimum size=19pt, inner sep=1pt, font=\footnotesize\bfseries},
    actpos/.style={circle, draw=teal!60!black, line width=1.2pt, fill=teal!18, minimum size=19pt, inner sep=1pt, font=\footnotesize\bfseries, text=teal!50!black},
    actneg/.style={circle, draw=red!70!black, line width=1.2pt, fill=red!14, minimum size=19pt, inner sep=1pt, font=\footnotesize\bfseries, text=red!70!black},
    actleaf/.style={circle, draw=blue!70!black, line width=1.2pt, fill=blue!14, minimum size=19pt, inner sep=1pt, font=\footnotesize\bfseries, text=blue!70!black},
}
\node[actpos] (n4) at (0, -0.72) {$4$};
\node[tnode]  (n2) at (-3.1, -1.62) {$2$};
\node[actneg] (n6) at (3.1, -1.62) {$6$};
\node[tnode]  (n1) at (-4.65, -2.52) {$1$};
\node[tnode]  (n3) at (-1.55, -2.52) {$3$};
\node[actleaf](n5) at (1.55, -2.52) {$5$};
\node[tnode]  (n7) at (4.65, -2.52) {$7$};

\draw[black!45, thick] (n4) -- (n2) node[midway, above left, font=\scriptsize, text=black!60] {$-1$};
\draw[black!45, thick] (n2) -- (n1);
\draw[black!45, thick] (n2) -- (n3);
\draw[black!45, thick] (n6) -- (n7);

\draw[teal!60!black, very thick, -{Stealth[length=6pt]}] (n4) -- (n6)
    node[midway, above right, font=\scriptsize\bfseries, text=teal!50!black] {$\epsilon_4 = +1$};
\draw[red!70!black, very thick, -{Stealth[length=6pt]}] (n6) -- (n5)
    node[midway, above left, font=\scriptsize\bfseries, text=red!70!black] {$\epsilon_6 = -1$};
\node[font=\scriptsize\bfseries, text=blue!70!black] at (0.60, -2.52) {$\epsilon_5 = +1$};

\draw[thick, -{Stealth[length=6pt]}, black!75] (-5.00, -3.42) -- (4.95, -3.42)
    node[right, font=\scriptsize\bfseries] {ratio $r = |\xi|/|\tau|$};

\foreach \x/\lbl in {-4.65/1, -3.1/2, -1.55/3, 0/4, 1.55/5, 3.1/6, 4.65/7} {
    \draw[black!55] (\x, -3.33) -- (\x, -3.51);
    \node[font=\scriptsize, anchor=north] at (\x, -3.54) {$a_{\lbl}/2$};
}
\draw[dashed, teal!60!black] (n4) -- (0, -3.33);
\draw[dashed, blue!70!black] (n5) -- (1.55, -3.33);
\draw[dashed, red!70!black]  (n6) -- (3.1, -3.33);

\node[font=\fontsize{6.6pt}{8.0pt}\selectfont, text=black!80, align=left, draw=black!35, rounded corners=2pt, fill=black!3, inner sep=3.0pt, minimum height=25pt] at (-3.18, -4.64)
    {Stopped walk: $|F(z)| \le B|\eta(z)|$, $B = \lceil A\sqrt{m}\rceil$\\
     Active path peak: $\max_j |\sum_{i \le j} h_i| \ge m/3$};

\node[font=\fontsize{6.6pt}{8.0pt}\selectfont\bfseries, text=teal!45!black, align=center, draw=teal!55!black, thick, rounded corners=2pt, fill=teal!8, inner sep=3.0pt, minimum height=25pt] at (2.88, -4.64)
    {Prefix $T_{a_5}^\lambda$: captures $+1$ at nodes $4, 5$\\
     and annihilates $-1$ at node $6$};
\end{scope}
\end{tikzpicture}
\caption{Quantitative scaling and mechanism behind the aperture-entropy law and universal divergence. Panel~(a) plots the exact $O(m^2)$ dynamic-programming median of the normalized stopped-tree witness $\frac{1}{B}\max_{j \le N}|\sum_{i \le j} h_i(\epsilon)|$ ($B = \lceil 2\sqrt{m}\rceil$, $N = 2^m - 1$, $m = 2, 4, \dots, 24$) alongside the Lemma~\ref{lem:block} deterministic unstopped lower bound $(m/3)/B$ and the reference $\tfrac{1}{6}\sqrt{\log_2(1 + N)}$ curve (Proposition~\ref{prop:weak-lower}, valid for every $\lambda > 0$); by contrast, the singular boundary shells at $p \ge 2$ remain uniformly $O(1)$ across all octaves~\eqref{eq:boundary-unif}. Panel~(b) depicts the inorder labeling of $\mathcal{T}_3$ ($N = 7$, $a_{j+1} \ge 8 a_j$): along any unstopped active path (here $4 \to 6 \to 5$ with signs $+1, -1, +1$), inorder places every $+1$ ancestor strictly left of every $-1$ ancestor on the frequency-ratio axis, so testing at $a_5$ captures nodes $4, 5$ while $T_{a_5}^\lambda$ annihilates node~$6$, forcing a prefix sum $\ge m/3$ under the uniform envelope $|F| \le B|\eta|$.}
\label{fig:mechanism}
\end{figure}

Throughout Sections~\ref{sec:lower} and~\ref{sec:divergence}, write $z = (x, t) \in \R^n \times \R = \R^{n+1}$, $w = (\xi, \tau) \in \R^n \times \R$, and $r(w) := |\xi|/|\tau|$ for $\tau \neq 0$, using the Fourier transform convention
\[
\widehat{f}(w) := \int_{\R^{n+1}} f(z) e^{-i w \cdot z}\,dz,
\qquad
f(z) = \frac{1}{(2\pi)^{n+1}} \int_{\R^{n+1}} \widehat{f}(w) e^{i w \cdot z}\,dw.
\]
Set $m_\lambda(s) := (1 - s^2)_+^\lambda$ for $s \ge 0$, so that $m_a^\lambda(\xi, \tau) = m_\lambda(r(w)/a)$ for $\tau \neq 0$. Fix once and for all a real, nonzero Schwartz function $\eta \in \Sch(\R^{n+1})$ whose Fourier transform $\widehat{\eta} \in C_c^\infty(\R^{n+1})$ is real, even, and compactly supported. Because $\widehat{\eta}$ has compact support, $\eta$ extends to a nonzero entire function on $\C^{n+1}$, so its real zero set has Lebesgue measure zero; in particular $\eta(z) \neq 0$ for almost every $z \in \R^{n+1}$.

\subsection{The Finite Block Lemma}

\begin{lemma}[Finite Block Lemma]
\label{lem:block}
Fix integers $n \ge 2$, $m \ge 1$, a real parameter $A \ge 2$, $B := \lceil A\sqrt{m} \rceil$, and $N := 2^m - 1$. Let $0 < a_1 < a_2 < \dots < a_N$ satisfy $a_{j+1} \ge 8 a_j$ for every $1 \le j < N$. Given any bounded cube $Q \subset \R^{n+1}$, any $\varepsilon > 0$, and any compact interval $I = [\lambda_0, \lambda_1] \subset (0, \infty)$, there exists a real Schwartz function $F \in \Sch(\R^{n+1})$ with compact Fourier support satisfying
\[
|F(z)| \le B |\eta(z)| \quad \text{for all } z \in \R^{n+1},
\qquad
\supp\widehat{F} \subset \bigcup_{j=1}^N \Bigl\{w = (\xi, \tau) : \tau \neq 0,\; \frac{a_j}{3} < r(w) < \frac{2a_j}{3}\Bigr\},
\]
together with an exceptional measurable set $E_Q \subset Q$ of measure $|E_Q| \le (A^{-2} + \varepsilon)|Q|$ such that for every $z \in Q \setminus E_Q$,
\[
\max_{1 \le j \le N} \inf_{\lambda \in I} |T_{a_j}^\lambda F(z)| \ge \Bigl(\frac{m}{3} - 1 - C_I\Bigr) |\eta(z)| - 1,
\]
where $C_I := \frac{16}{63} \max_{\lambda \in I} \bigl(\lambda \max\{1, (3/4)^{\lambda - 1}\}\bigr)$ depends only on $I$ and is completely independent of $n$, $Q$, the apertures $a_j$, $m$, $A$, and $\varepsilon$. Moreover, the Fourier $L^1$ norm $\|\widehat{F}\|_{L^1(\R^{n+1})}$ is bounded by a finite constant depending only on $m$, $A$, $\varepsilon$, and $\eta$ (and not on the cube $Q$, the interval $I$, or the apertures $a_j$).
\end{lemma}

\begin{proof}
Consider the full rooted binary tree $\mathcal{T}_m$ of $m$ levels (depth $0$ at the root through depth $m - 1$ at the leaves), which has $N = 2^m - 1$ vertices. Label the vertices of $\mathcal{T}_m$ by $1, 2, \dots, N$ in inorder: recursively, all vertices in the left subtree of a vertex precede that vertex, and all vertices in its right subtree follow it. For each proper ancestor $i$ of a vertex $j$, define $\sigma_{ij} := +1$ if $j$ lies in the right subtree of $i$ and $\sigma_{ij} := -1$ if $j$ lies in the left subtree of $i$. Let $\Anc(j)$ denote the set of proper ancestors of $j$, ordered from the root down to the parent of $j$. Call a vertex $j \in \{1, \dots, N\}$ \emph{live} if every proper prefix sum along the path from the root to $j$,
\[
S(u; j) := \sum_{\substack{i \in \Anc(j) \\ i \preceq u}} \sigma_{ij} \qquad (u \in \Anc(j)),
\]
satisfies $|S(u; j)| < B$. In particular, the root is always live (with empty ancestor set).

For any real vector $s = (s_1, \dots, s_N) \in [-1, 1]^N$, define the multilinear polynomial
\[
h_j(s) := \mathbf{1}_{\{j \text{ live}\}}\, s_j \prod_{i \in \Anc(j)} \frac{1 + \sigma_{ij} s_i}{2} \qquad (1 \le j \le N).
\]
Since $s_i \in [-1, 1]$, every factor $(1 + \sigma_{ij} s_i)/2$ lies in $[0, 1]$, whence $|h_j(s)| \le 1$. To bound the full sum $\sum_{j=1}^N h_j(s)$ everywhere on $[-1, 1]^N$, construct a Markov walk on $\mathcal{T}_m$ parameterized by $s$: starting at the root, whenever the walk stands at a live vertex $j$, draw a random sign $X_j \in \{-1, +1\}$ with mean $\E[X_j] = s_j$ (independently of previous draws), add $X_j$ to the running sum, and move to the right child if $X_j = +1$ and to the left child if $X_j = -1$; stop immediately upon reaching cumulative sum $\pm B$ or after completing $m$ steps. The probability that the walk visits a live vertex $j$ is precisely $\prod_{i \in \Anc(j)} (1 + \sigma_{ij} s_i)/2$, and the expected step taken upon visiting $j$ is $s_j$. By linearity of expectation, $\sum_{j=1}^N h_j(s)$ equals the expectation of the stopped cumulative sum $S_\tau$. Because every trajectory satisfies $|S_\tau| \le B$ identically, one obtains the uniform pointwise bound
\[
\Bigl|\sum_{j=1}^N h_j(s)\Bigr| \le B \qquad \text{for all } s \in [-1, 1]^N.
\]

Next, suppose $\epsilon = (\epsilon_1, \dots, \epsilon_N) \in \{-1, +1\}^N$ is a sign vector. Then the walk is deterministic, tracing a unique root-to-leaf path $v_0, v_1, \dots, v_{L-1}$ of length $L \le m$ (stopping early only if the cumulative sum hits $\pm B$ before step $m$). Only vertices on this active path have $h_j(\epsilon) \neq 0$, and at each active vertex $v_k$ one has $h_{v_k}(\epsilon) = \epsilon_{v_k}$. Suppose the walk does not stop early, so $L = m$. If $\epsilon_{v_k} = +1$, then all subsequent active vertices $v_{k+1}, \dots, v_{m-1}$ lie in the right subtree of $v_k$ and therefore strictly follow $v_k$ in inorder. Symmetrically, if $\epsilon_{v_k} = -1$, then all subsequent active vertices lie in the left subtree of $v_k$ and strictly precede $v_k$ in inorder. By induction along the active path, when the $m$ nonzero values $h_{v_k}(\epsilon)$ are listed in increasing inorder label $j \in \{1, \dots, N\}$, all $P$ entries equal to $+1$ strictly precede all $m - P$ entries equal to $-1$. Consequently, if $P \ge 1$ and $j_+$ denotes the inorder label of the last $+1$ entry, the prefix $\sum_{i \le j_+} h_i(\epsilon)$ equals $P$, while the full sum $\sum_{i \le N} h_i(\epsilon)$ equals $2P - m$. Since
\[
\max\bigl(P,\, |2P - m|\bigr) \ge \frac{m}{3} \qquad \text{for every } P \in [0, m]
\]
(minimized when $P = m - 2P$, i.e., $P = m/3$, and giving $|0 - m| = m \ge m/3$ when $P = 0$), every unstopped sign vector $\epsilon \in \{-1, +1\}^N$ satisfies
\[
\max_{1 \le j \le N} \Bigl|\sum_{i=1}^j h_i(\epsilon)\Bigr| \ge \frac{m}{3}.
\]
When $\epsilon$ consists of independent fair signs $\Prob(\epsilon_j = \pm 1) = 1/2$, extend the active root-to-leaf path through all $m$ levels regardless of hitting $\pm B$; the resulting unstopped running sums $S_k = \sum_{r=0}^{k-1} \epsilon_{v_r}$ ($1 \le k \le m$) form a standard $m$-step symmetric simple random walk with $\E[S_m^2] = m$. By Kolmogorov's maximal inequality (equivalently Doob's $L^2$ maximal inequality for the martingale $S_k$), the probability of stopping before step $m$ satisfies
\[
\Prob\Bigl(\max_{1 \le k \le m-1} |S_k| \ge B\Bigr) \le \frac{\E[S_m^2]}{B^2} = \frac{m}{B^2} \le A^{-2}.
\]

Now choose a real, zero-mean trigonometric polynomial $q(\theta) = \sum_{0 < |k| \le K} c_k e^{i k \theta}$ with $|q(\theta)| \le 1$ for all $\theta \in \R$ (for instance, a Fej\'er mean of the even $2\pi$-periodic step function $\sgn(\cos\theta)$) approximating $\sgn(\cos\theta)$ in $L^1(\T)$. Note that $q$ has zero constant term ($c_0 = 0$) and real symmetry $c_{-k} = \overline{c_k}$. Because the $N$ prefix polynomials $P_j(s) := \sum_{i=1}^j h_i(s)$ are uniformly continuous on $[-1, 1]^N$, there exists $\delta_1 = \delta_1(m, A) > 0$ such that $\|s - \epsilon\|_\infty \le \delta_1$ implies $\max_{1 \le j \le N} |P_j(s) - P_j(\epsilon)| \le 1$. Choose the Fej\'er degree $K = K(m, A, \varepsilon)$ large enough that
\[
\frac{1}{2\pi} \int_0^{2\pi} |q(\theta) - \sgn(\cos\theta)|\,d\theta \le \frac{\varepsilon \delta_1}{N}.
\]
Notice that $q$ and its Fourier $\ell^1$ norm $\|q\|_{A(\T)} := \sum_{0 < |k| \le K} |c_k|$ depend solely on $m$, $A$, and $\varepsilon$.

For any choice of carrier frequencies $w_1, \dots, w_N \in \R^{n+1}$ and phases $\theta = (\theta_1, \dots, \theta_N) \in \T^N$, set
\[
s_j(z; \theta) := q(w_j \cdot z + \theta_j), \qquad F_j(z; \theta) := \eta(z) h_j(s(z; \theta)), \qquad F(z; \theta) := \sum_{j=1}^N F_j(z; \theta).
\]
Since $q$ and $\eta$ are real and $|h_j| \le 1$, each $F_j(\cdot; \theta)$ is a real Schwartz function, and the uniform stopped-walk bound gives $|F(z; \theta)| \le B |\eta(z)|$ everywhere on $\R^{n+1}$ for every choice of carriers and phases. Expanding $h_j(s(z; \theta))$ into exponentials yields a finite linear combination of modulates $e^{i (k w_j + v) \cdot z} \eta(z)$, where $k$ runs over the nonzero integers $0 < |k| \le K$ appearing in $q$ and $v$ runs over the finite set $\mathcal{V}_j$ of integer combinations $\sum_{i \in \Anc(j)} k_i w_i$ with $|k_i| \le K$. Crucially, every term in $F_j(\cdot; \theta)$ carries a nonzero integer multiple $k w_j$ of $w_j$ (because $q$ has zero mean and $s_j$ multiplies the ancestor product), and the sum of the moduli of all Fourier coefficients in $F_j(\cdot; \theta)$ is bounded by
\[
M_j := \|q\|_{A(\T)} \prod_{i \in \Anc(j)} \frac{1 + \|q\|_{A(\T)}}{2}
\le \|q\|_{A(\T)} \Bigl(\max\Bigl\{1,\, \frac{1 + \|q\|_{A(\T)}}{2}\Bigr\}\Bigr)^{m-1},
\]
independently of the carriers $w_1, \dots, w_N$ and independently of the phases $\theta \in \T^N$. Consequently,
\[
\|\widehat{F}(\cdot; \theta)\|_{L^1(\R^{n+1})} \le \sum_{j=1}^N M_j \|\widehat{\eta}\|_{L^1(\R^{n+1})}
\]
depends only on $m$, $A$, $\varepsilon$, and $\eta$.

Choose the carrier vectors $w_1, \dots, w_N \in \R^{n+1}$ recursively in ancestor-first order (from depth $0$ down to depth $m - 1$), fixing each $w_i = (\xi_i, \tau_i)$ along a ray with $\tau_i > 0$ and $r(w_i) = |\xi_i|/\tau_i = a_i/2$. Once all proper ancestors of $i$ have been chosen, the finite set $\mathcal{V}_i$ of ancestor frequency combinations is fixed, and $\supp\widehat{\eta}$ is a fixed compact set. As $|w_i| \to \infty$ along the ray $r(w_i) = a_i/2$, every frequency $w = k w_i + v + \zeta$ with $0 < |k| \le K$, $v \in \mathcal{V}_i$, and $\zeta \in \supp\widehat{\eta}$ satisfies $\tau = k\tau_i + v_\tau + \zeta_\tau \neq 0$ and
\[
r(k w_i + v + \zeta) = \frac{|k\xi_i + v_\xi + \zeta_\xi|}{|k\tau_i + v_\tau + \zeta_\tau|} \longrightarrow \frac{|\xi_i|}{\tau_i} = \frac{a_i}{2}
\]
uniformly over all $0 < |k| \le K$, $v \in \mathcal{V}_i$, and $\zeta \in \supp\widehat{\eta}$ (including negative harmonics $k < 0$ because $r(-w) = r(w)$). Since the compact family $\{m_\lambda(\cdot / a_j) : \lambda \in I,\, 1 \le j \le N\}$ is equicontinuous on $[a_i/3, 2a_i/3]$, taking $|w_i|$ sufficiently large guarantees both
\[
\supp\widehat{F_i}(\cdot; \theta) \subset \Bigl\{w : \tau \neq 0,\; \frac{a_i}{3} < r(w) < \frac{2a_i}{3}\Bigr\}
\]
and, by Fourier inversion and the phase-independent $L^1$ bound on $\widehat{F_i}$,
\[
\sup_{\lambda \in I} \bigl\|T_{a_j}^\lambda F_i(\cdot; \theta) - m_\lambda(a_i/(2a_j)) F_i(\cdot; \theta)\bigr\|_{L^\infty(\R^{n+1})} \le \frac{1}{N}
\qquad (1 \le j \le N)
\]
uniformly for every $\theta \in \T^N$. Because later descendants do not enter $F_i$, these bounds persist through the end of the recursion.

Now examine the action of $T_{a_j}^\lambda$ on $F(\cdot; \theta) = \sum_{i=1}^N F_i(\cdot; \theta)$ for each $1 \le j \le N$ and $\lambda \in I$. For $i > j$, the separation hypothesis gives $a_i \ge 8 a_j$, so every frequency $w \in \supp\widehat{F_i}$ satisfies $r(w) > a_i/3 \ge \frac{8}{3} a_j > a_j$, whence $T_{a_j}^\lambda F_i \equiv 0$ identically. For $i \le j$, one has $a_i/(2a_j) \le \frac{1}{2} \cdot 8^{-(j-i)}$, so $(a_i/(2a_j))^2 \le \frac{1}{4} \cdot 8^{-2(j-i)} \in [0, 1/4]$. By the mean value theorem applied to $u \mapsto (1 - u)^\lambda$ on $[0, 1/4]$,
\[
\begin{aligned}
\sum_{i=1}^j \bigl|1 - m_\lambda(a_i/(2a_j))\bigr|
&\le \max_{\mu \in I}\bigl(\mu \max\{1, (3/4)^{\mu - 1}\}\bigr) \sum_{k=0}^\infty \frac{1}{4} \cdot 8^{-2k} \\
&= \frac{16}{63} \max_{\mu \in I}\bigl(\mu \max\{1, (3/4)^{\mu - 1}\}\bigr) = C_I.
\end{aligned}
\]
Since $|F_i(z; \theta)| \le |\eta(z)|$, summing the approximation errors over $1 \le i \le j$ gives, for every $z \in \R^{n+1}$, every $1 \le j \le N$, every $\lambda \in I$, and every $\theta \in \T^N$,
\[
\Bigl|T_{a_j}^\lambda F(z; \theta) - \eta(z) \sum_{i=1}^j h_i(s(z; \theta))\Bigr|
\le \sum_{i=1}^j \frac{1}{N} + \sum_{i=1}^j \bigl|1 - m_\lambda(a_i/(2a_j))\bigr|\, |\eta(z)|
\le 1 + C_I |\eta(z)|.
\]

Finally, with the carriers $w_1, \dots, w_N$ fixed, let $\theta = (\theta_1, \dots, \theta_N)$ be uniformly distributed on $\T^N$. At each fixed $z \in Q$, the translated angles $w_j \cdot z + \theta_j \pmod{2\pi}$ are independent and uniform on $\T$. Define the random signs $\epsilon_j(z; \theta) := \sgn(\cos(w_j \cdot z + \theta_j))$, which are independent fair signs. By Markov's inequality and the union bound over $1 \le j \le N$,
\[
\Prob_\theta\bigl(\|s(z; \theta) - \epsilon(z; \theta)\|_\infty > \delta_1\bigr)
\le \sum_{j=1}^N \frac{\E_\theta[|q(w_j \cdot z + \theta_j) - \sgn(\cos(w_j \cdot z + \theta_j))|]}{\delta_1}
\le \varepsilon.
\]
Combining this with the Kolmogorov stopping bound $A^{-2}$, at every fixed $z \in Q$ the probability over $\theta \in \T^N$ that
\[
\max_{1 \le j \le N} \Bigl|\sum_{i=1}^j h_i(s(z; \theta))\Bigr| < \frac{m}{3} - 1
\]
is at most $A^{-2} + \varepsilon$. Integrating over $z \in Q$ and applying Fubini's theorem yields a single deterministic phase tuple $\theta^* \in \T^N$ such that the exceptional set $E_Q \subset Q$ where the displayed maximum falls below $m/3 - 1$ has measure at most $(A^{-2} + \varepsilon)|Q|$. Setting $F := F(\cdot; \theta^*)$ and combining with the uniform comparison estimate yields
\[
\max_{1 \le j \le N} \inf_{\lambda \in I} |T_{a_j}^\lambda F(z)| \ge \Bigl(\frac{m}{3} - 1 - C_I\Bigr)|\eta(z)| - 1
\]
for all $z \in Q \setminus E_Q$.
\end{proof}

\subsection{Proof of the Weak-\texorpdfstring{$L^p$}{Lp} Aperture Lower Bound in Theorem~\ref{thm:entropy}}

\begin{proposition}[Weak-$L^p$ Lower Bound]
\label{prop:weak-lower}
For every $n \ge 2$, every $1 \le p < \infty$, every $\lambda > 0$, and every nonempty subset $E \subset (0, \infty)$,
\[
\Bigl\|\sup_{a \in E} |T_a^\lambda|\Bigr\|_{L^p(\R^{n+1}) \to L^{p,\infty}(\R^{n+1})}
\ge c_{n, p, \lambda} \sqrt{\log(1 + D(E))},
\]
with the left-hand side equal to $+\infty$ whenever $D(E) = \infty$.
\end{proposition}

\begin{proof}
Fix once and for all a bounded cube $Q \subset \R^{n+1}$ on which $|\eta(z)| \ge \eta_0 > 0$ (possible since $\eta \not\equiv 0$ is continuous). First observe that if $E$ is nonempty and $a_0 \in E$, one may test directly on the same fixed cube $Q$ using the real Schwartz input $g_T(x, t) := \eta(x, t) \cos(T t)$ ($T > 0$), which satisfies $|g_T(z)| \le |\eta(z)|$ everywhere and $\supp\widehat{g_T} \subset (\supp\widehat{\eta} + (0, T)) \cup (\supp\widehat{\eta} - (0, T))$. As $T \to \infty$, the frequency ratio $r(w) = |\xi|/|\tau|$ tends uniformly to $0$ on $\supp\widehat{g_T}$, so $m_{a_0}^\lambda(w) \to 1$ uniformly there; by Fourier inversion, choosing $T = T(a_0, \lambda)$ sufficiently large yields $\|T_{a_0}^\lambda g_T - g_T\|_{L^\infty(\R^{n+1})} < \eta_0 / 4$. Moreover, by periodic averaging of $\cos(T t)$ on the cube $Q$, for all sufficiently large $T$ the subset $Q_T := \{(x, t) \in Q : |\cos(T t)| \ge 1/2\}$ has measure $|Q_T| \ge \frac{1}{2} |Q|$ (indeed $|\{\theta \in [0, 2\pi] : |\cos\theta| \ge 1/2\}| = \frac{4\pi}{3} > \pi$). On $Q_T$ one has $|T_{a_0}^\lambda g_T(z)| \ge \frac{1}{2}|\eta(z)| - \eta_0/4 \ge \eta_0 / 4$, while $\|g_T\|_{L^p} \le \|\eta\|_{L^p}$, giving
\[
\Bigl\|\sup_{a \in E} |T_a^\lambda|\Bigr\|_{L^p \to L^{p,\infty}}
\ge \frac{(\eta_0 / 4) (|Q|/2)^{1/p}}{\|\eta\|_{L^p}} =: c_0(n, p) > 0
\]
via an input dominated pointwise by $|\eta|$ on the fixed cube $Q$. This already yields the stated lower bound whenever $1 \le D(E) \le D_0$, for any finite threshold $D_0 = D_0(\lambda)$.

Now fix the singleton order interval $I = \{\lambda\}$ and set $m_0(\lambda) := \max\bigl\{4,\, \lceil 6(1 + C_{\{\lambda\}} + 2/\eta_0) \rceil\bigr\}$. Assume first that $D(E)$ is finite and satisfies $D(E) \ge 4(2^{m_0(\lambda)} - 1)$. Partition the $D(E)$ occupied dyadic indices $j \in \Z$ (those with $E \cap [2^j, 2^{j+1}) \neq \emptyset$) according to $j \bmod 4$. By the pigeonhole principle, some residue class contains at least $\lceil D(E)/4 \rceil$ occupied indices. Selecting one aperture from $E \cap [2^j, 2^{j+1})$ for each such index in increasing order gives a sequence whose consecutive terms lie in intervals separated by at least four dyadic steps, so $a_{k+1} \ge 2^{j_k + 4} = 8 \cdot 2^{j_k + 1} > 8 a_k$. Let $m \ge m_0(\lambda)$ be the largest integer with $N := 2^m - 1 \le \lceil D(E)/4 \rceil$; then $m \ge c_1 \log(1 + D(E))$ for an absolute constant $c_1 > 0$.

Apply Lemma~\ref{lem:block} to the first $N$ selected apertures with $A = 2$, $\varepsilon = 1/4$, the cube $Q$, and $I = \{\lambda\}$. On the set $Q \setminus E_Q$, whose measure is at least $(1 - 1/4 - 1/4)|Q| = \frac{1}{2}|Q|$, one has
\[
\sup_{a \in E} |T_a^\lambda F(z)| \ge \Bigl(\frac{m}{3} - 1 - C_{\{\lambda\}}\Bigr)\eta_0 - 1 \ge \frac{\eta_0}{6} m,
\]
by the choice of $m \ge m_0(\lambda)$. Setting $\widetilde{F} := F / B$, one has the uniform pointwise envelope $|\widetilde{F}(z)| \le |\eta(z)|$ everywhere on $\R^{n+1}$ (hence $\|\widetilde{F}\|_{L^p} \le \|\eta\|_{L^p}$), while $B = \lceil 2\sqrt{m} \rceil \le 3\sqrt{m}$ yields $\sup_{a \in E} |T_a^\lambda \widetilde{F}(z)| \ge \frac{\eta_0}{18} \sqrt{m}$ on $Q \setminus E_Q$. Therefore,
\[
\frac{\|\sup_{a \in E} |T_a^\lambda \widetilde{F}|\|_{L^{p,\infty}}}{\|\widetilde{F}\|_{L^p}}
\ge \frac{\frac{\eta_0}{18} \sqrt{m} \cdot (\frac{1}{2}|Q|)^{1/p}}{\|\eta\|_{L^p}}
= c_2(n, p, \lambda) \sqrt{m} \gtrsim_{n, p, \lambda} \sqrt{\log(1 + D(E))}.
\]
If $D(E) = \infty$, the same argument applies to finite subsets of $E$ with arbitrarily large $D$, forcing the weak-$L^p$ operator norm to be $+\infty$.
\end{proof}

\section{Simultaneous Universal Almost-Everywhere Divergence}
\label{sec:divergence}

I now glue the finite blocks of Lemma~\ref{lem:block} to prove Theorem~\ref{thm:div}, establishing universal simultaneous almost-everywhere divergence for all $\lambda > 0$ (and thereby refuting the pointwise-convergence prediction of~\cite[Conjecture~1, p.~3]{CHLY25} throughout its proposed range $\lambda > \lamSt(n, p)$ for every $2 \le p < \infty$, alongside the weak-$L^p$ maximal unboundedness of Proposition~\ref{prop:weak-lower}).

\begin{theorem}[Universal Simultaneous Almost-Everywhere Divergence --- Proof of Theorem~\ref{thm:div}]
\label{thm:div-proof}
Let $n \ge 2$, and let $\{a_k\}_{k=1}^\infty \subset (0, \infty)$ be any prescribed sequence satisfying either $\lim_{k \to \infty} a_k = +\infty$ or $\lim_{k \to \infty} a_k = 0$. Then there exists a single real continuous function $f \in C_0(\R^{n+1})$ satisfying the super-polynomial decay bound $|f(z)| \le |\eta(z)|$ everywhere on $\R^{n+1}$ (in particular $f \in \bigcap_{1 \le p \le \infty} L^p(\R^{n+1})$) such that for almost every $z \in \R^{n+1}$,
\[
\limsup_{k \to \infty} \inf_{\lambda \in I} |T_{a_k}^\lambda f(z)| = +\infty
\]
simultaneously for every compact interval $I \subset (0, \infty)$. In particular, for almost every $z \in \R^{n+1}$, $\limsup_{k \to \infty} |T_{a_k}^\lambda f(z)| = +\infty$ simultaneously for every $\lambda > 0$, with common divergent subsequences on every compact order interval.
\end{theorem}

\begin{proof}
The two asymptotic regimes are treated in Sections~\ref{subsec:div-inf} and~\ref{subsec:div-zero}, using the same fixed bump $\eta$, cubes $Q_b := [-b, b]^{n+1}$, and compact order intervals $I_b := [1/b, b]$ for $b = 1, 2, \dots$. For each $b \ge 1$, choose $A_b \ge 2$ and $\varepsilon_b > 0$ so that $(A_b^{-2} + \varepsilon_b)|Q_b| \le 2^{-b}$. Then pick an integer $m_b \ge 1$ large enough that, with $B_b := \lceil A_b \sqrt{m_b} \rceil$ and $c_b := 2^{-b} / B_b$,
\[
c_b\Bigl(\frac{m_b}{3} - 1 - C_{I_b}\Bigr) \ge b,
\]
where $C_{I_b}$ is the constant from Lemma~\ref{lem:block}; this is possible because $c_b m_b \asymp 2^{-b} A_b^{-1} \sqrt{m_b} \to \infty$ as $m_b \to \infty$. Set $N_b := 2^{m_b} - 1$.

\subsection{Case 1: Prescribed Sequence \texorpdfstring{$a_k \to +\infty$}{a(k) -> infinity}}
\label{subsec:div-inf}

Construct blocks $F_b \in \Sch(\R^{n+1})$ and finite disjoint aperture sublists $\mathcal{A}_b = \{a_{b,1} < \dots < a_{b, N_b}\} \subset \{a_k\}$ recursively for $b = 1, 2, \dots$. Let $H_{b-1} := \sum_{r=1}^{b-1} c_r F_r$ (with $H_0 \equiv 0$). Since $H_{b-1}$ is a finite sum of compactly Fourier-supported blocks whose Fourier supports lie in $\{\tau \neq 0\}$ at a positive distance from $\{\tau = 0\}$, the ratio $r(w) = |\xi|/|\tau|$ is uniformly bounded on $\supp\widehat{H_{b-1}}$, say $r(w) \le R_{b-1} < \infty$. As $a \to +\infty$, $m_\lambda(r(w)/a) = (1 - r(w)^2/a^2)_+^\lambda \to 1$ uniformly over $w \in \supp\widehat{H_{b-1}}$ and $\lambda \in I_b$. By Fourier inversion, there exists $L_b > 8 \max \mathcal{A}_{b-1}$ (taking $L_1 = 1$) such that every $a \ge L_b$ satisfies
\[
\sup_{\lambda \in I_b} \|T_a^\lambda H_{b-1} - H_{b-1}\|_{L^\infty(\R^{n+1})} \le 1.
\]
Because $a_k \to +\infty$, one may extract $N_b$ terms $\mathcal{A}_b = \{a_{b,1} < \dots < a_{b, N_b}\}$ from the tail of $\{a_k\}$ with $a_{b,1} \ge L_b$ and $a_{b, j+1} \ge 8 a_{b, j}$ for $1 \le j < N_b$. Apply Lemma~\ref{lem:block} to $\mathcal{A}_b$, $Q_b$, $A_b$, $\varepsilon_b$, and $I_b$ to obtain a real Schwartz block $F_b$ and an exceptional set $E_b \subset Q_b$ of measure $|E_b| \le 2^{-b}$.

Define
\[
f(z) := \sum_{b=1}^\infty c_b F_b(z).
\]
Since $|c_b F_b(z)| \le c_b B_b |\eta(z)| = 2^{-b} |\eta(z)|$ everywhere on $\R^{n+1}$, the series converges uniformly on $\R^{n+1}$ and in $L^p(\R^{n+1})$ for every $1 \le p \le \infty$, defining a real continuous function with $|f(z)| \le |\eta(z)|$ everywhere. Moreover, for any fixed $a > 0$, every block $b$ with $a_{b,1} > 3a$ satisfies $r(w) > a_{b,1}/3 > a$ on $\supp\widehat{F_b}$, so $T_a^\lambda F_b \equiv 0$ identically for all $\lambda > 0$. Consequently, for every fixed $a > 0$, the $L^2$ multiplier output $T_a^\lambda f$ equals the finite sum $\sum_{b : a_{b,1} \le 3a} c_b T_a^\lambda F_b$ of continuous functions (since $m_a^\lambda \widehat{F_b} \in L^1(\R^{n+1}) \cap L^2(\R^{n+1})$ for each block), furnishing a canonical everywhere-defined continuous representative independent of any uncountable null-set choice in $\lambda$.

Now let $a \in \mathcal{A}_b$ be any test aperture of block $b$. Every later block $b' > b$ has $a_{b',1} \ge L_{b'} > 8 \max \mathcal{A}_b \ge 8a > 3a$, so $T_a^\lambda F_{b'} \equiv 0$ identically. Hence for every $z \in Q_b \setminus E_b$ and $\lambda \in I_b$,
\[
T_a^\lambda f(z) = c_b T_a^\lambda F_b(z) + T_a^\lambda H_{b-1}(z),
\]
with $|T_a^\lambda H_{b-1}(z)| \le |H_{b-1}(z)| + 1 \le |\eta(z)| + 1$. By Lemma~\ref{lem:block} and the choice of $m_b$, there exists $a = a_{b, j^*(z)} \in \mathcal{A}_b$ (independent of $\lambda \in I_b$) such that
\[
\inf_{\lambda \in I_b} |T_a^\lambda f(z)|
\ge c_b\Bigl(\frac{m_b}{3} - 1 - C_{I_b}\Bigr)|\eta(z)| - c_b - |\eta(z)| - 1
\ge (b - 1)|\eta(z)| - 2.
\]
Because $\sum_{b=1}^\infty |E_b| \le \sum_{b=1}^\infty 2^{-b} < \infty$ and $\bigcup_{b_0 \ge 1} \bigcap_{b \ge b_0} Q_b = \R^{n+1}$, the Borel--Cantelli lemma implies that almost every $z \in \R^{n+1}$ belongs to $Q_b \setminus E_b$ for all sufficiently large $b$. Since $\eta(z) \neq 0$ almost everywhere and every compact interval $I \subset (0, \infty)$ is contained in $I_b$ for all large $b$, one obtains $\limsup_{k \to \infty} \inf_{\lambda \in I} |T_{a_k}^\lambda f(z)| = +\infty$ simultaneously for all compact $I \subset (0, \infty)$ at almost every $z \in \R^{n+1}$. Notice that while $f$ is continuous and decays faster than every inverse power in physical space, its Fourier transform does not belong to $L^1(\R^{n+1})$ (the block Fourier $L^1$ norms grow exponentially with $m_b$, whereas $c_b = 2^{-b}/B_b$ decays only like $m_b^{-1/2}$), in complete consistency with the fact that any function with $\widehat{f} \in L^1(\R^{n+1})$ satisfies uniform convergence $T_a^\lambda f \to f$ as $a \to \infty$ by dominated convergence.

\subsection{Case 2: Prescribed Sequence \texorpdfstring{$a_k \to 0$}{a(k) -> 0}}
\label{subsec:div-zero}

When $a_k \to 0$, earlier blocks are annihilated at later test apertures while later blocks act nearly as the identity at earlier test apertures. To control the infinite tail cleanly without circularity, let $\Lambda_b := \sum_{j=1}^{N_b} M_{b, j} \|\widehat{\eta}\|_{L^1(\R^{n+1})} < \infty$ denote the explicit Fourier $L^1$ upper bound from the proof of Lemma~\ref{lem:block}, which depends only on $m_b$, $A_b$, $\varepsilon_b$, and $\eta$ (and not on the choice of aperture list $\mathcal{A}_b$). Construct $\mathcal{A}_b = \{a_{b,1} < \dots < a_{b, N_b}\} \subset \{a_k\}$ recursively for $b = 1, 2, \dots$. Let $a_{\min}^{(b-1)} := \min \bigcup_{r=1}^{b-1} \mathcal{A}_r$ for $b \ge 2$ (and set $a_{\min}^{(0)} := 1$), and define the positive lower threshold
\[
\alpha_b := \min\Bigl\{\frac{1}{b},\; a_{\min}^{(b-1)}\Bigr\} > 0.
\]
For any aperture $a \ge \alpha_b$, any $\lambda \in I_b$, and any frequency $w$ with $r(w) \le \frac{2}{3} \delta_b < \alpha_b$, the mean value theorem gives
\[
\bigl|1 - m_\lambda(r(w)/a)\bigr| \le C'_{I_b} \frac{(2\delta_b/3)^2}{\alpha_b^2}
\]
whenever $2\delta_b/(3\alpha_b) \le 1/2$. Choose $\delta_b \in (0, \alpha_b/8)$ small enough that
\[
\frac{c_b \Lambda_b}{(2\pi)^{n+1}} \sup_{\substack{a \ge \alpha_b \\ \lambda \in I_b,\, 0 \le r \le 2\delta_b/3}} \bigl|1 - m_\lambda(r/a)\bigr| \le 2^{-b}.
\]
Since $a_k \to 0$, one may extract $N_b$ terms from the tail of $\{a_k\}$, all lying in $(0, \delta_b)$, whose sorted order $a_{b,1} < \dots < a_{b, N_b}$ satisfies $a_{b, j+1} \ge 8 a_{b, j}$. Apply Lemma~\ref{lem:block} to $\mathcal{A}_b$, $Q_b$, $A_b$, $\varepsilon_b$, and $I_b$ to obtain the real Schwartz block $F_b$ and exceptional set $E_b \subset Q_b$ with $|E_b| \le 2^{-b}$. Since $\supp\widehat{F_b} \subset \{r(w) < \frac{2}{3} a_{b, N_b} < \frac{2}{3}\delta_b\}$, Fourier inversion yields
\[
\sup_{\substack{a \ge \alpha_b \\ \lambda \in I_b}} \bigl\|(T_a^\lambda - \Id)(c_b F_b)\bigr\|_{L^\infty(\R^{n+1})} \le 2^{-b}.
\]

Set $f := \sum_{b=1}^\infty c_b F_b$. As in Case~1, $f$ is real, continuous, and satisfies $|f(z)| \le |\eta(z)|$ everywhere. Fix any $a > 0$ and any compact interval $I \subset (0, \infty)$. For all sufficiently large $b$ one has $I \subset I_b$ and $a \ge 1/b \ge \alpha_b$, so
\[
\sup_{\lambda \in I} \|T_a^\lambda(c_b F_b)\|_{L^\infty(\R^{n+1})} \le \|c_b F_b\|_{L^\infty} + 2^{-b} \le 2^{-b}(\|\eta\|_{L^\infty} + 1).
\]
Thus the series $\sum_{b=1}^\infty c_b T_a^\lambda F_b$ converges uniformly on $\R^{n+1} \times I$ (and in $L^2(\R^{n+1})$), providing a continuous everywhere-defined representative of the $L^2$ multiplier $T_a^\lambda f$ simultaneously for all $\lambda > 0$.

Now fix a block $b \ge 1$ and any test aperture $a \in \mathcal{A}_b$. Every earlier block $r < b$ satisfies $a_{r, 1} \ge a_{\min}^{(b-1)} \ge \alpha_b > 8\delta_b > 8 a_{b, N_b} \ge 8a$, so every frequency $w \in \supp\widehat{F_r}$ has $r(w) > a_{r,1}/3 > \frac{8}{3}a > a$, whence $T_a^\lambda F_r \equiv 0$ identically. Meanwhile, for every later block $b' > b$, one has $a \ge a_{\min}^{(b'-1)} \ge \alpha_{b'}$ and $I_b \subset I_{b'}$, so for all $\lambda \in I_b$ and $z \in \R^{n+1}$,
\[
|T_a^\lambda(c_{b'} F_{b'})(z)| \le |c_{b'} F_{b'}(z)| + |(T_a^\lambda - \Id)(c_{b'} F_{b'})(z)| \le 2^{-b'}(|\eta(z)| + 1).
\]
Summing over $b' > b$ yields $\bigl|\sum_{b' > b} c_{b'} T_a^\lambda F_{b'}(z)\bigr| \le 2^{-b}(|\eta(z)| + 1) \le |\eta(z)| + 1$. Consequently, for every $z \in Q_b \setminus E_b$, there exists $a \in \mathcal{A}_b$ such that
\[
\inf_{\lambda \in I_b} |T_a^\lambda f(z)|
\ge c_b\Bigl(\frac{m_b}{3} - 1 - C_{I_b}\Bigr)|\eta(z)| - c_b - |\eta(z)| - 1
\ge (b - 1)|\eta(z)| - 2.
\]
Applying the Borel--Cantelli lemma exactly as in Case~1 completes the proof of Theorem~\ref{thm:div-proof}.
\end{proof}

\section{Discussion}
\label{sec:discussion}

Theorems~\ref{thm:stein}--\ref{thm:div} expose a clean structural separation between fixed-aperture (or frequency-slab) cone multipliers and unrestricted anisotropic cone means. On the positive side, wave local smoothing~\cite{OAI079} together with the planar $AA^*$ Schur estimate (Lemma~\ref{lem:planar}), Banach-valued scale recombination (Lemma~\ref{lem:banach-sq}), and temporal Chang--Wilson--Wolff control (Lemma~\ref{lem:cww}) settles Stein's 1979 conjecture across all dimensions $d \ge 3$, establishes the exact $\sqrt{\log(1 + D(E))}$ maximal law across bounded-octave aperture sets, and closes the frequency-slab maximal gap of~\cite{CHLY25} for all $p > 2(n+1)/n$. On the negative side, the failure of unrestricted cone means in Theorem~\ref{thm:div} and Proposition~\ref{prop:weak-lower} is an intrinsic consequence of the scale-invariant frequency ratio $|\xi|/|\tau|$: for $2 \le p < \infty$, the singular boundary shells are uniformly bounded across arbitrarily many octaves~\eqref{eq:boundary-unif}, yet the smooth interior where $m_a^\lambda = 1$ at ratio zero forces universal almost-everywhere divergence regardless of how large $\lambda > 0$ is. Three natural questions remain open.

\begin{question}[Almost-everywhere slab convergence for $1 < p < 2$]
For $n \ge 2$, $1 < p < 2$, and smoothness order $\lambda$ in the intermediate window
\[
\lamSt(n, p) < \lambda \le (n+1)\Bigl(\frac{1}{p} - \frac{1}{2}\Bigr),
\]
fixed-aperture $L^p$ boundedness holds (Theorem~\ref{thm:stein}) while strong interval maximal boundedness fails (Proposition~\ref{prop:interval-nec}). Does almost-everywhere convergence $\lim_{a \to \infty} T_a^\lambda f = f$ hold for $f \in L^p(\R^{n+1})$ supported on a temporal frequency slab $0 < c_1 \le |\tau| \le c_2 < \infty$ in this range, or does pointwise divergence already occur below $(n+1)(1/p - 1/2)$?
\end{question}

\begin{question}[Weak-type endpoints at $\lambda = \lamMax(n, p)$]
For a fixed nondegenerate compact aperture interval $J \subset (0, \infty)$ and $1 < p < 2$, Proposition~\ref{prop:interval-nec} leaves open whether $\sup_{a \in J} |T_a^\lambda|$ is bounded from $L^p(\R^{n+1})$ into weak $L^{p, \infty}(\R^{n+1})$ at the critical endpoint $\lambda = (n+1)(1/p - 1/2)$ (and similarly at $\lambda = \lamSt(n, p) > 0$ for $p > 2n/(n-1)$).
\end{question}

\begin{question}[Sparse aperture sets within a single octave]
Theorem~\ref{thm:entropy} characterizes the maximal norm completely in terms of the dyadic octave count $D(E)$ once $\lambda > \lamMax(n, p)$. At the critical boundary $\lambda = 0$ on $L^2(\R^{n+1})$ (where Proposition~\ref{prop:interval-nec} shows that every nondegenerate interval fails), what geometric or metric-entropy invariant of a countable set $E \subset [1, 2]$ governs $L^2$ boundedness of $\sup_{a \in E} |T_a^0|$?
\end{question}

\appendix

\section{Sharpness and Necessity of the Critical Thresholds}
\label{app:sharp}

This appendix verifies that both critical thresholds $\lamSt(n, p)$ in Theorem~\ref{thm:stein} (for all $p \neq 2$, noting that at the single-aperture endpoint $p = 2, \lambda = 0$ the indicator multiplier $m_a^0(\xi, \tau) := \mathbf{1}_{|\xi| < a|\tau|}$ for $\tau \neq 0$ and $0$ at $\tau = 0$ is trivially bounded on $L^2(\R^{n+1})$ by Plancherel) and $\lamMax(n, p)$ in Theorems~\ref{thm:entropy} and~\ref{thm:slab} (for all $1 < p < \infty$, including $p = 2, \lambda = 0$ on every nondegenerate compact aperture interval) are strictly necessary for strong $L^p$ boundedness.

\subsection{Single-Aperture Necessity: \texorpdfstring{$\lambda > \lamSt(n, p)$}{lambda > lambdaSt(n, p)}}

\begin{proposition}[Single-Aperture Necessity]
\label{prop:single-nec}
Let $n \ge 2$, $1 < p < \infty$ with $p \neq 2$, $a > 0$, and $\lambda \ge 0$. If $T_a^\lambda$ is bounded on $L^p(\R^{n+1})$, then necessarily
\[
\lambda > \lamSt(n, p) = \max\Bigl\{0,\; n\Bigl|\frac{1}{p} - \frac{1}{2}\Bigr| - \frac{1}{2}\Bigr\}.
\]
\end{proposition}

\begin{proof}
By the $t$-dilation $(x, t) \mapsto (x, at)$, one may set $a = 1$. Let $S^\lambda$ denote the $n$-dimensional Bochner--Riesz multiplier $\widehat{S^\lambda g}(\xi) = (1 - |\xi|^2)_+^\lambda \widehat{g}(\xi)$ on $\R^n$. The de Leeuw restriction inequality is verified~\cite{dL65},
\[
\|S^\lambda\|_{L^p(\R^n) \to L^p(\R^n)} \le \|T_1^\lambda\|_{L^p(\R^{n+1}) \to L^p(\R^{n+1})},
\]
directly as follows. Fix $g \in \Sch(\R^n)$ and a nonzero $\varphi \in \Sch(\R)$ with $\supp\widehat{\varphi} \subset (-1/2, 1/2)$. For $R \ge 1$, set $F_R(x, t) := g(x) e^{i t} \varphi(t/R)$, so $\|F_R\|_{L^p(\R^{n+1})} = R^{1/p} \|g\|_{L^p(\R^n)} \|\varphi\|_{L^p(\R)}$ and $\widehat{F_R}(\xi, \tau) = \widehat{g}(\xi)\, R \widehat{\varphi}(R(\tau - 1))$. Substituting $\tau = 1 + u/R$ in Fourier inversion gives
\[
e^{-i R s} (T_1^\lambda F_R)(x, R s) = \frac{1}{(2\pi)^{n+1}} \int_{\R} \int_{\R^n} e^{i x \cdot \xi + i s u} \Bigl(1 - \frac{|\xi|^2}{(1 + u/R)^2}\Bigr)_+^\lambda \widehat{g}(\xi) \widehat{\varphi}(u)\,d\xi\,du.
\]
As $R \to \infty$, the multiplier converges pointwise to $(1 - |\xi|^2)_+^\lambda$ for every $(\xi, u)$ (everywhere if $\lambda > 0$, and for all $|\xi| \neq 1$, hence almost everywhere, if $\lambda = 0$) while remaining bounded by $1$. By the dominated convergence theorem, $e^{-i R s}(T_1^\lambda F_R)(x, R s) \to (S^\lambda g)(x) \varphi(s)$ for every $(x, s) \in \R^{n+1}$. Applying Fatou's lemma after rescaling $t = R s$ yields
\[
\|S^\lambda g\|_{L^p(\R^n)} \|\varphi\|_{L^p(\R)}
\le \liminf_{R \to \infty} R^{-1/p} \|T_1^\lambda F_R\|_{L^p(\R^{n+1})}
\le \|T_1^\lambda\|_{p \to p} \|g\|_{L^p(\R^n)} \|\varphi\|_{L^p(\R)},
\]
proving $\|S^\lambda\|_{p \to p} \le \|T_1^\lambda\|_{p \to p}$.

When $\lambda = 0$ and $p \neq 2$, Fefferman's ball multiplier theorem~\cite{Fef71} shows that $S^0$ is unbounded on $L^p(\R^n)$, forcing $\lambda > 0$. For $\lambda > 0$, choose $g \in \Sch(\R^n)$ with $\widehat{g} \equiv 1$ on $B(0, 2)$. Then $S^\lambda g$ equals the Bochner--Riesz kernel~\cite{Her54}
\[
K_\lambda(x) = \frac{1}{(2\pi)^n} \int_{|\xi| \le 1} (1 - |\xi|^2)^\lambda e^{i x \cdot \xi}\,d\xi
= \frac{2^\lambda \Gamma(\lambda + 1)}{(2\pi)^{n/2}} \frac{J_{n/2 + \lambda}(|x|)}{|x|^{n/2 + \lambda}},
\]
whose standard Bessel asymptotic gives
\[
|K_\lambda(x)| = c_{n,\lambda} |x|^{-(n+1)/2 - \lambda} \Bigl|\cos\Bigl(|x| - \frac{\pi(n + 2\lambda + 1)}{4}\Bigr)\Bigr| + O(|x|^{-(n+3)/2 - \lambda})
\]
as $|x| \to \infty$ with $c_{n, \lambda} = \pi^{-(n+1)/2} 2^{\lambda + (1-n)/2} \Gamma(\lambda + 1) > 0$. Integrating $|K_\lambda(x)|^p$ in polar coordinates shows $K_\lambda \in L^p(\R^n)$ if and only if $p\bigl(\frac{n+1}{2} + \lambda\bigr) > n$, which rearranges to $\lambda > \frac{n}{p} - \frac{n+1}{2} = n\bigl(\frac{1}{p} - \frac{1}{2}\bigr) - \frac{1}{2}$ (yielding the sharp positive lower bound for $1 < p < \frac{2n}{n+1}$). By self-adjointness of $T_1^\lambda$, boundedness on $L^p(\R^{n+1})$ is equivalent to boundedness on $L^{p'}(\R^{n+1})$, yielding $\lambda > n\bigl(\frac{1}{2} - \frac{1}{p}\bigr) - \frac{1}{2} = \frac{n-1}{2} - \frac{n}{p}$ for $2 < p < \infty$ as well. Moreover, if the fixed-aperture bound holds on the class of inputs supported in the temporal frequency slab $c_1 \le |\tau| \le c_2$, take $\tau_0 \in (c_1, c_2)$ and replace $e^{it}$ above by $e^{i\tau_0 t}$; these inputs lie in the slab for all sufficiently large $R$, and the same limit gives the full $L^p(\R^n)$ Bochner--Riesz bound for $S^\lambda$ at radius $a\tau_0$, which is equivalent by spatial dilation to radius one. Since $S^\lambda$ is self-adjoint on $\R^n$, duality directly yields the same necessary condition $\lambda > \lamSt(n, p)$ on the slab class for all $p \neq 2$ (including $p > 2$ strong necessity in Theorem~\ref{thm:slab}). For any nonzero smooth cutoff $\psi_{\mathrm{slab}}$, one restricts first to a smaller open band on which $\psi_{\mathrm{slab}}$ is nonvanishing and divides by it using a smooth cutoff supported there.
\end{proof}

\subsection{Interval Maximal Necessity for \texorpdfstring{$1 < p \le 2$}{1 < p <= 2}: \texorpdfstring{$\lambda > (n+1)(1/p - 1/2)$}{lambda > (n+1)(1/p - 1/2)}}

For $2 < p < \infty$, the maximal threshold $\lamMax(n, p) = \max\{0, \frac{n-1}{2} - \frac{n}{p}\}$ already coincides with $\lamSt(n, p)$ and is therefore strictly necessary by Proposition~\ref{prop:single-nec} even at a single aperture. For $1 < p \le 2$, however, taking a supremum over a nondegenerate compact aperture interval forces $\lambda > (n+1)(1/p - 1/2)$ (strictly above $\lamSt(n, p)$ for $1 < p < 2$, and ruling out $\lambda = 0$ even at $p = 2$), even when the input is restricted to any temporal frequency slab $0 < c_1 \le |\tau| \le c_2 < \infty$.

\begin{proposition}[Sharp Interval Threshold for $1 < p \le 2$]
\label{prop:interval-nec}
Let $n \ge 2$, $1 < p \le 2$, and $\lambda \ge 0$. Let $J \subset (0, \infty)$ be any nondegenerate compact interval and let $0 < c_1 < c_2 < \infty$. If the maximal operator $\sup_{a \in J} |T_a^\lambda f|$ maps $\{f \in \Sch(\R^{n+1}) : \supp\widehat{f} \subset \{c_1 \le |\tau| \le c_2\}\}$ boundedly from $L^p(\R^{n+1})$ into $L^p(\R^{n+1})$, then necessarily
\[
\lambda > (n+1)\Bigl(\frac{1}{p} - \frac{1}{2}\Bigr).
\]
In particular, at $p = 2$ and $\lambda = 0$, the interval maximal operator $\sup_{a \in J} |T_a^0|$ is unbounded on $L^2(\R^{n+1})$ even on every frequency slab. Moreover, for $1 < p < 2$, boundedness into weak $L^{p, \infty}(\R^{n+1})$ forces $\lambda \ge (n+1)(1/p - 1/2)$.
\end{proposition}

\begin{proof}
An isotropic spacetime dilation centers the temporal band $(c_1, c_2)$ at $3/2$ without changing $J$. Independently, a spatial dilation $(D_c f)(x, t) := f(cx, t)$ centers $J$ at $3/2$ without changing the temporal band, since $(T_a^\lambda D_c f)(x, t) = (T_{a/c}^\lambda f)(cx, t)$ while both $L^p$ and $L^{p,\infty}$ norms scale by $c^{-n/p}$. Retain $c_1, c_2, J$ for the rescaled data, and choose $0 < h \le 1/8$ with $[3/2 - h, 3/2 + h] \subset J$ (so $[3/2 - h, 3/2 + h] \subset [11/8, 13/8]$). Fix once for each $n$ smooth nonnegative cutoffs $\psi_2 \in C_c^\infty((1/2, 4))$ with $\psi_2 \equiv 1$ on $[1, 3]$ and $\psi_3 \in C_c^\infty(S^{n-1})$ supported in the spherical cap $\{\omega \in S^{n-1} : |\omega - e_1| < \delta_0\}$ (with $\delta_0 \in (0, 1/4)$ fixed small) such that $\psi_3(\omega) = 1$ for $|\omega - e_1| \le \delta_0/2$, where $e_1 = (1, 0, \dots, 0) \in S^{n-1}$, and choose a nonnegative cutoff $\psi_1 \in C_c^\infty\bigl((5/4, 7/4) \cap (c_1, c_2)\bigr)$ normalized so that $\int_{\R} \psi_1(\tau)\,d\tau = 1$. Define $f \in \Sch(\R^{n+1})$ by
\[
\widehat{f}(\xi, \tau) := \psi_1(\tau)\, \psi_2(|\xi|)\, \psi_3\Bigl(\frac{\xi}{|\xi|}\Bigr).
\]
Then $\supp\widehat{f} \subset \{(\xi, \tau) : c_1 \le \tau \le c_2\}$ and $0 < \|f\|_{L^p(\R^{n+1})} < \infty$.

For every $a \in [3/2 - h, 3/2 + h] \subset [11/8, 13/8]$ and $\tau \in \supp\psi_1 \subset (5/4, 7/4)$, the product $a\tau$ lies in $(55/32, 91/32) \subset [1, 3]$, where $\psi_2(a\tau) = 1$. Passing to spherical coordinates $\xi = \rho \omega$ ($\rho > 0$, $\omega \in S^{n-1}$) in Fourier inversion gives, for $x = r\theta$ ($r = |x| > 0$, $\theta \in S^{n-1}$),
\[
(T_a^\lambda f)(r\theta, t) = \frac{1}{(2\pi)^{n+1}} \int_{\R} e^{i t \tau} \psi_1(\tau) \int_0^{a\tau} \Bigl(1 - \frac{\rho^2}{a^2\tau^2}\Bigr)^\lambda \psi_2(\rho) \rho^{n-1} I(\rho r, \theta)\,d\rho\,d\tau,
\]
where
\[
I(\Lambda, \theta) := \int_{S^{n-1}} e^{i \Lambda \theta \cdot \omega} \psi_3(\omega)\,d\sigma(\omega).
\]

Restrict attention to the open conical spacetime wedge
\[
W := \Bigl\{(r\theta, t) \in \R^n \times \R : r > R_0,\; |\theta - e_1| < \frac{\delta_0}{4},\; -\Bigl(\frac{3}{2} + h\Bigr) r < t < -\Bigl(\frac{3}{2} - h\Bigr) r\Bigr\},
\]
with $R_0 \ge 1$ to be chosen large. For every $\theta$ with $|\theta - e_1| < \delta_0/4$, the phase $\omega \mapsto \theta \cdot \omega$ on $S^{n-1}$ has a unique critical point in $\supp\psi_3$, namely $\omega = \theta$ (the antipodal critical point $-\theta$ lies at distance greater than $1 > \delta_0$ outside $\supp\psi_3$). In geodesic normal coordinates around $\theta$ on $S^{n-1}$, $\theta \cdot \omega = 1 - \frac{1}{2}|u|^2 + O(|u|^4)$ has nondegenerate Hessian $-I_{n-1}$ of signature $-(n-1)$. Standard stationary phase on $S^{n-1}$ therefore yields, uniformly for $|\theta - e_1| < \delta_0/4$ and $\Lambda = \rho r \ge 1$,
\[
I(\Lambda, \theta) = e^{i \Lambda} \Bigl(\Bigl(\frac{2\pi}{\Lambda}\Bigr)^{\frac{n-1}{2}} e^{-i \frac{\pi(n-1)}{4}} \psi_3(\theta) + E_1(\Lambda, \theta)\Bigr),
\]
where $|\partial_\Lambda^k E_1(\Lambda, \theta)| \le C_k \Lambda^{-(n-1)/2 - 1 - k}$ for every integer $k \ge 0$. Notice that $\psi_3(\theta) = 1$ throughout $W$.

Next evaluate the radial integral in $\rho \in [0, a\tau]$ for $a \in [3/2 - h, 3/2 + h]$ and $\tau \in \supp\psi_1$. Substitute $s := a\tau - \rho \in [0, a\tau]$, so that $e^{i \rho r} = e^{i a\tau r} e^{-i s r}$ and
\[
1 - \frac{\rho^2}{a^2\tau^2} = \frac{2s}{a\tau}\Bigl(1 - \frac{s}{2a\tau}\Bigr).
\]
For the main term of $I(\rho r, \theta)$, the radial integral takes the form
\[
\Bigl(\frac{2\pi}{r}\Bigr)^{\frac{n-1}{2}} e^{-i\frac{\pi(n-1)}{4}} e^{i a\tau r} \int_0^{a\tau} s^\lambda e^{-i s r} G(s; a\tau)\,ds,
\]
where
\[
G(s; a\tau) := \Bigl(\frac{2}{a\tau}\Bigr)^\lambda \Bigl(1 - \frac{s}{2a\tau}\Bigr)^\lambda \psi_2(a\tau - s)\, (a\tau - s)^{\frac{n-1}{2}}
\]
is smooth on $[0, a\tau]$, vanishes identically for $s \ge a\tau - 1/2$, and satisfies $G(0; a\tau) = 2^\lambda (a\tau)^{(n-1)/2 - \lambda}$ (since $\psi_2(a\tau) = 1$). Fix a smooth cutoff $\chi_0 \in C_c^\infty((-1, 1))$ with $\chi_0 \equiv 1$ on $[0, 1/2]$; since $a\tau - 1/2 > 39/32 > 1$, one has $\supp\chi_0 \cap [0, \infty) \subset [0, 1] \subset [0, a\tau - 1/2]$. Decompose $G(s; a\tau) = G(0; a\tau) \chi_0(s) e^{-s} + s \widetilde{G}(s; a\tau)$, where $\widetilde{G}(\cdot; a\tau) \in C^\infty([0, \infty))$ vanishes identically for $s \ge a\tau - 1/2$. For the first piece,
\[
\begin{aligned}
\int_0^\infty s^\lambda \chi_0(s) e^{-(1 + i r)s}\,ds
&= \int_0^\infty s^\lambda e^{-(1 + i r)s}\,ds - \int_0^\infty s^\lambda (1 - \chi_0(s)) e^{-(1 + i r)s}\,ds \\
&= \frac{\Gamma(\lambda + 1)}{(1 + i r)^{\lambda + 1}} + O_{M, \lambda}(r^{-M})
\end{aligned}
\]
for every $M \ge 1$ (integrating by parts $M$ times on the second integral, which vanishes identically on $[0, 1/2]$), and $(1 + ir)^{-\lambda - 1} = e^{-i\frac{\pi(\lambda + 1)}{2}} r^{-\lambda - 1} + O_\lambda(r^{-\lambda - 2})$. For the remainder $\int_0^{a\tau} s^{\lambda + 1} \widetilde{G}(s; a\tau) e^{-i s r}\,ds$, insert a smooth cutoff $\zeta(r s)$ with $\zeta \equiv 1$ on $[0, 1]$ and $\supp\zeta \subset (-2, 2)$: the region $s \le 2/r$ contributes $O(r^{-\lambda - 2})$ directly, while on $s \ge 1/r$ integrating by parts $K := \lceil \lambda \rceil + 3$ times (with no boundary terms since $1 - \zeta(rs) = 0$ near $0$ and $\widetilde{G} = 0$ near $a\tau$) yields
\[
\Bigl|\int_{1/r}^{a\tau} s^{\lambda + 1} (1 - \zeta(r s)) \widetilde{G}(s; a\tau) e^{-i s r}\,ds\Bigr|
\lesssim_{n, \lambda} r^{-K} \Bigl(\int_{1/r}^{2/r} r^K s^{\lambda + 1}\,ds + \int_{1/r}^{a\tau} s^{\lambda + 1 - K}\,ds\Bigr)
\lesssim_{n, \lambda} r^{-\lambda - 2}.
\]
Combining both pieces gives
\[
\int_0^{a\tau} s^\lambda e^{-i s r} G(s; a\tau)\,ds
= 2^\lambda \Gamma(\lambda + 1) e^{-i\frac{\pi(\lambda + 1)}{2}} (a\tau)^{\frac{n-1}{2} - \lambda} r^{-\lambda - 1} + O_{n,\lambda}(r^{-\lambda - 2})
\]
uniformly in $a \in [11/8, 13/8]$ and $\tau \in \supp\psi_1$. Applying the same cutoff-and-integration-by-parts bound to the angular remainder $E_1(\rho r, \theta)$ (whose $k$-th derivative in $s$ is $O_k(r^{-(n-1)/2 - 1})$ uniformly on $\rho \in [1/2, 4]$) produces an error of at most $O_{n,\lambda}(r^{-(n+1)/2 - \lambda - 1})$.

Now substitute this asymptotic back into the $\tau$-integral and, at each point $(r\theta, t) \in W$, evaluate at the specific aperture $a(x, t) := -t/r \in (3/2 - h, 3/2 + h) \subset J$. (Observe that the radial Laplace--Fourier evaluation and $s \sim r^{-1}$ remainder estimate above remain valid verbatim at $\lambda = 0$, where $\Gamma(1) = 1$ and $\int_0^\infty e^{-(1+ir)s}\,ds = -i r^{-1} + O(r^{-2})$.) Because $t + a(x, t) r = 0$ identically, the oscillatory factor $e^{i(t + a r)\tau}$ equals $1$, and no further cancellation occurs in $\tau$:
\[
(T_{a(x, t)}^\lambda f)(r\theta, t)
= \frac{2^\lambda \Gamma(\lambda + 1)}{(2\pi)^{\frac{n+3}{2}}} e^{-i\frac{\pi(n + 2\lambda + 1)}{4}} \Bigl(\int_{\R} \psi_1(\tau) (a\tau)^{\frac{n-1}{2} - \lambda}\,d\tau\Bigr) r^{-\frac{n+1}{2} - \lambda} + O_{n, \lambda}\bigl(r^{-\frac{n+1}{2} - \lambda - 1}\bigr).
\]
Since $\psi_1 \ge 0$ has unit integral $\int_{\R} \psi_1(\tau)\,d\tau = 1$ (and only $\int_{\R} \psi_1(\tau)\,d\tau = 1$ enters the integrated error bound, uniformly across arbitrarily narrow slabs) while $(a\tau)^{(n-1)/2 - \lambda}$ is bounded strictly below by a positive constant on $[11/8, 13/8] \times (5/4, 7/4)$, the leading coefficient has modulus bounded below by a constant $2 c_{n,\lambda} > 0$ depending only on $n$ and $\lambda$. Choosing $R_0 = R_0(n, \lambda)$ sufficiently large absorbs the error term, giving
\[
\sup_{a \in J} |T_a^\lambda f(r\theta, t)| \ge |T_{-t/r}^\lambda f(r\theta, t)| \ge c_{n, \lambda}\, r^{-\frac{n+1}{2} - \lambda} \qquad \text{for all } (r\theta, t) \in W.
\]

Finally, integrate over the wedge $W$ using $dx\,dt = r^{n-1}\,dr\,d\sigma(\theta)\,dt$, where for each fixed $(r, \theta)$ the time variable $t$ ranges over an interval of length $2h r$. Thus
\[
\int_W \Bigl(\sup_{a \in J} |T_a^\lambda f(x, t)|\Bigr)^p dx\,dt
\ge c'_{n, p, \lambda, h} \int_{R_0}^\infty r^{n - p\left(\frac{n+1}{2} + \lambda\right)}\,dr,
\]
where $c'_{n, p, \lambda, h} > 0$ depends on $n, p, \lambda, h$ and the chosen cutoffs. This integral diverges whenever $n - p\bigl(\frac{n+1}{2} + \lambda\bigr) \ge -1$, which rearranges identically to $\lambda \le (n+1)(1/p - 1/2)$ (and in particular gives logarithmic divergence $\int_{R_0}^\infty r^{-1}\,dr = +\infty$ at $p = 2, \lambda = 0$). Hence strong $L^p$ boundedness forces strict inequality $\lambda > (n+1)(1/p - 1/2)$ for every $1 < p \le 2$. Similarly, for $1 < p < 2$ and every sufficiently small level $\alpha > 0$, the superlevel set inside $W$ contains the subwedge $\{(r\theta, t) \in W : R_0 < r < (c_{n,\lambda}/\alpha)^{1/((n+1)/2 + \lambda)}\}$, whose $(n+1)$-dimensional measure is bounded below by $c''_{n,\lambda,h} \alpha^{-(n+1)/((n+1)/2 + \lambda)}$ for small $\alpha > 0$. Consequently, $\alpha^p |\{z \in W : \sup_{a \in J} |T_a^\lambda f(z)| > \alpha\}| \ge c''_{n,\lambda,h} \alpha^{p - (n+1)/((n+1)/2 + \lambda)}$, which blows up as $\alpha \to 0^+$ whenever $\lambda < (n+1)(1/p - 1/2)$. Thus weak-$L^p$ boundedness forces $\lambda \ge (n+1)(1/p - 1/2)$. Geometrically, the interval failure even at $p = 2, \lambda = 0$ reflects the fact that varying the aperture tilts the normal directions of the light cone (allowing $a(x, t) = -t/r$ to align with an open $(n+1)$-dimensional wedge), whereas radial dilations of a sphere preserve all unit normal directions.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

\end{document}